\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15586A}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Adam Guetz},pdftitle={Which Sheet Fits the Circle? Three Ways to Recognize a Critical Plabic Tiling}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\lt}{\tilde\lambda}
\newcommand{\hf}{\tfrac12}
\graphicspath{{figures/}}
\pdftrailerid{}
\newtheoremstyle{plainer}{6pt}{4pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{plainer}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{parts}{\begin{enumerate}\setlength{\itemsep}{1pt}}{\end{enumerate}}
\title{Which Sheet Fits the Circle?\\[6pt]\large Three ways to recognize a critical plabic tiling}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{\nolinkurl{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 25, 2026}
\begin{document}
\maketitle

\begin{abstract}
A sheet of paper with a given outline can be creased in many ways so that it folds flat along all its creases at once. The sheets in this paper come from the positive Grassmannian, and their creases form plabic tilings. Some outlines belong to a critical sheet: folded, all its corners lie on one circle. We describe three ways to recognize this sheet among all sheets with its outline. First, only it fits. If the folded corners of the outline lie on a circle, then every other sheet has a folded corner outside this circle and another one inside, where the corners of all crease patterns count. Second, it has no tension, where the tension measures how unequal the distances from one point to the folded corners are. If the outline changes a little, each crease pattern has exactly one sheet nearby with the least tension, and to first order this is the same sheet for all of them. One family of outlines is an exception. Third, its point of the Grassmannian is the best explanation of a simple experiment, which draws sets of labels with probabilities proportional to the minors, times positive numbers that come from splines. In this experiment each crease is used with a chance equal to the share of the circle that it cuts off. Far from critical outlines, the least tension depends on the crease pattern in our tests. A smooth sum over the facets that sees only the folded places of their corners, or only the open ones, cannot repair this: if such a sum never depends on the crease pattern, then it depends only on the outline. Sums that also use the names of the corners can do more. We study a family of them from the theory of integrable systems. For $3\le k\le n-3$, the sums of this family for which a critical sheet is balanced form a space of dimension four, apart from constants. The same is true for inverted critical sheets, and for spiral sheets, in which each label changes the size of the facets by a factor.
\end{abstract}

\section{Sheets with one outline}

Fold a creased sheet of paper flat, along all its creases at once. We see its outline twice, open and folded. This does not tell us how the sheet is creased inside: Figure~\ref{fits} shows three sheets with the same outline. The one in the middle is special. When it is folded, all its corners lie on one circle. It is a \emph{critical sheet} \cite{GalashinC,OneCircle}. How can we recognize it among all sheets with its outline? We describe three ways. Only the critical sheet fits into the circle (Section~\ref{fitsec}). It is the sheet without tension, and for outlines close by, there is one closest sheet (Section~\ref{closesec}). And it is the best explanation of an experiment (Section~\ref{bestsec}). For outlines that are far from critical, Section~\ref{othersec} asks whether another tension could single out one sheet.

\begin{figure}[ht]\centering
\includegraphics[width=\linewidth]{fits}
\caption{Three sheets with the same outline, open (above) and folded flat (below). The folded corners of the outline lie on a circle. In the middle, all other corners do too. On the left and on the right, some corners lie outside the circle (orange) and some inside (light blue). Here $n=7$ and $k=3$.}\label{fits}
\end{figure}

\paragraph{Crease patterns.} Let $1\le k\le n-1$, and put the labels $1,\dots,n$ in this order around a circle. We count labels modulo $n$, and we write $S+a$ and $S-a$ for $S\cup\{a\}$ and $S\setminus\{a\}$. Two sets $S$ and $T$ of $k$ labels are \emph{weakly separated} if a chord of the circle separates the labels that belong only to $S$ from those that belong only to $T$. A \emph{crease pattern} is a largest collection of sets of $k$ labels, any two of them weakly separated. Its sets are the \emph{corners}. There are $k(n-k)+1$ of them, among them the \emph{outer corners} $I_a=\{a,\dots,a+k-1\}$. If the sets of a collection are weakly separated from each other, then some crease pattern contains them all \cite[Theorem~1.3]{OPS}.
\begin{itemize}\setlength{\itemsep}{1pt}
\item A set $K$ of $k-1$ labels gives a white facet. Its corners are the sets $K+a$ in the pattern.
\item A set $L$ of $k+1$ labels gives a black facet. Its corners are the sets $L-a$ in the pattern.
\item If there are fewer than three such corners, there is no facet.
\end{itemize}
The facets form a tiling of an $n$-gon with the corners $I_1,\dots,I_n$, called a plabic tiling. A crease from $K+a$ to $K+b$ has the white facet $K$ on one side and the black facet $K+a+b$ on the other. Let $a,b,c,d$ be in this order around the circle. If a pattern contains $S+a+c$ and its four neighbors $S+a+b$, $S+b+c$, $S+c+d$ and $S+d+a$, a \emph{square move} replaces $S+a+c$ by $S+b+d$. Such moves lead from every crease pattern to every other one \cite[Theorem~1.4]{OPS}.

\paragraph{Sheets.} Now let $2\le k\le n-2$. We follow Galashin \cite{Galashin} and describe a sheet by numbers at the sides of its outline. Take a real $k\times n$ matrix $C$ with the columns $c_1,\dots,c_n$ whose maximal minors are all positive, and complex numbers
\[
\lambda_a=\gamma c_a\qquad\text{and}\qquad\lt_a\quad\text{with}\quad\sum_{a=1}^n\lt_ac_a=0 ,
\]
where $\gamma$ is a row of $k$ complex numbers. We continue them to all whole numbers $a$ by $c_{a+n}=(-1)^{k-1}c_a$, and the same for $\lambda$ and $\lt$. Let $b_a$ be the angle from $\lambda_{a-1}$ to $\lambda_a$, and let $\pi-w_a$ be the angle from $\lt_{a-1}$ to $\lt_a$. We ask that all $b_a$ and $w_a$ can be chosen between $0$ and $\pi$, so that
\begin{equation}\label{angles}
b_1+\dots+b_n=(k-1)\pi\qquad\text{and}\qquad w_1+\dots+w_n=(n-k-1)\pi .
\end{equation}
Then $C$, $\lambda$ and $\lt$ together are a \emph{sheet}. We can crease it by each of the crease patterns, and it folds flat along all the creases \cite[Theorem~1.3 and Lemma~4.6]{Galashin}. We need the following about it.
\begin{itemize}\setlength{\itemsep}{1pt}
\item All facets are convex. On the open sheet, their corners $K+a$ or $L-a$ run counterclockwise in the order of the labels $a$. Folding turns the white facets, and it turns the black facets over.
\item The side from $I_a$ to $I_{a+1}$ is $2\,\overline{\lambda_a}\,\lt_a$ on the open sheet and $2\,\lambda_a\lt_a$ on the folded one.
\item At every inner corner, the angles of the white facets add up to $\pi$, and so do those of the black facets. At the outer corner $I_a$, the white angles add up to $w_a$ and the black ones to $b_a$ \cite[Definition~1.2 and Lemma~5.5]{Galashin}.
\end{itemize}
The sheet stays the same if we multiply $c_a$ and $\lambda_a$ by a positive number and $\lt_a$ by its inverse, or if we change the basis of the space spanned by the rows of $C$. Up to such factors and up to motions, the two outlines determine $\lambda$ and $\lt$, and we say that sheets with the same $\lambda$ and $\lt$ have the same outline. They differ in the space spanned by the rows of $C$. This space contains the real and the imaginary part of $\lambda$, and it is orthogonal to those of $\lt$. So the sheets with one outline form an open part of a Grassmannian $\Gr(k-2,n-4)$, with $(k-2)(n-k-2)$ dimensions. For $k=2$ and for $k=n-2$ there is only one sheet. For $n=6$ and $k=3$ the sheets with one outline form an interval.

\paragraph{All corners at once.} A sheet has a place for every set of $k$ labels, not only for the corners of one crease pattern. For each label $i$, let $\tau_i$ be the row of $k$ real numbers with $\tau_ic_a=0$ for $i-k<a<i$ and $\tau_ic_i=1$. Put $Z_{I_1}=0$ and $Z_{I_{a+1}}=Z_{I_a}+2\lt_ac_a$. These are columns of $k$ complex numbers.

\begin{lemma}[All corners at once]\label{all}
\begin{parts}
\item The number $f_i=\tau_iZ_{I_a}$ is the same for all outer corners $I_a$ that contain $i$.
\item For each set $S$ of $k$ labels there is exactly one $Z_S\in\C^k$ with $\tau_iZ_S=f_i$ for all $i\in S$.
\item In every crease pattern that contains $S$, the corner $S$ is at $x_S=\overline\gamma Z_S$ on the open sheet and at $y_S=\gamma Z_S$ on the folded one, up to a shift.
\item Let $a$ and $b$ be labels in a set $L$ of $k+1$ labels, and let $K=L-a-b$. Then $Z_{L-a}-Z_{L-b}$ is $h_L$ times a real column that $\tau_i$ sends to $0$ for all $i\in K$. The complex number $h_L$ does not depend on $a$ and $b$.
\end{parts}
\end{lemma}
\begin{proof}
(a) If $I_a$ and $I_{a+1}$ both contain $i$, then $i-k<a<i$, and so $\tau_ic_a=0$. After one round we are back, because $\sum_a\lt_ac_a=0$.

(b) The rows $\tau_i$ form the twist of $C$, and all maximal minors of this matrix are positive \cite[Section~7.3]{MS}. So any $k$ of the rows are independent. For $S=I_a$ we get the old $Z_{I_a}$.

(d) The rows $\tau_i$ with $i\in L$ satisfy one linear relation $\sum_{i\in L}\mu_i\tau_i=0$, and all $\mu_i$ are different from $0$. Let $h_L=\sum_{i\in L}\mu_if_i$. For $i\in K$, both $\tau_iZ_{L-a}$ and $\tau_iZ_{L-b}$ are $f_i$. Moreover $\tau_bZ_{L-a}=f_b$ and, by the relation, $\tau_bZ_{L-b}=f_b-h_L/\mu_b$. So $\tau_b$ takes the value $h_L/\mu_b$ on the difference. The difference is $h_L$ times a real column, because the rows are real.

(c) Take a crease pattern. Galashin builds the sheet from a complex number $F_K$ for each white facet and $\tilde F_L$ for each black facet \cite[Section~1.7]{Galashin}. The crease between two facets is $\kappa\overline{F_K}\tilde F_L$ on the open sheet and $\kappa F_K\tilde F_L$ on the folded one, with a real number $\kappa$ that does not depend on $\lambda$ and $\lt$. The outer side from $I_a$ to $I_{a+1}$ has only one facet. If it is black, $\lambda_a$ takes the place of the missing number $F$. If it is white, then $2\lt_a$ takes the place of the missing number $\tilde F$, and $\kappa F_K=\lambda_a$ for this facet $K$. In both cases the side is $2\lambda_a\lt_a$ on the folded sheet, as it has to be. That the sides of each facet add up to $0$ gives one real linear equation for the numbers $F$ at each black facet, and one for the numbers $\tilde F$ at each white facet. The values at the outline determine all others. So $F_K=\gamma D_K$, where the real columns $D_K$ solve the same equations with $c_a$ in place of $\lambda_a$. In particular, $\kappa D_K=c_a$ for a white facet $K$ at the outer side from $I_a$ to $I_{a+1}$. Now walk along the creases, and add $\kappa\tilde F_LD_K$ instead of $\kappa\tilde F_LF_K$. Along the outer side from $I_a$ to $I_{a+1}$ we add $2\lt_ac_a$, whatever the color of its facet is. This gives a column $Z'_S\in\C^k$ for each corner $S$, with $Z'_{I_a}=Z_{I_a}$. The corner $S$ is at $\overline\gamma Z'_S$ and at $\gamma Z'_S$.

It remains to see that $\tau_iZ'_S=f_i$ if $i\in S$. By a theorem of Affolter, Glick, Pylyavskyy and Ramassamy, the columns $D_K$ are determined by their values at the outline, and $\tau_iD_K=0$ for all $i\in K$ \cite[Propositions~6.16 and~6.22]{AGPR}. (Their labels are ours minus $k$.) So $\tau_iZ'$ does not change along a crease whose two ends contain $i$. The corners that contain $i$ lie on one side of the strand of $i$, so these creases and the outline connect them all. Hence $\tau_iZ'_S=f_i$.
\end{proof}

\paragraph{Critical sheets.} Take angles $\theta_1<\dots<\theta_n<\theta_1+\pi$, and put $\theta_{j+n}=\theta_j+\pi$ and $v_j=e^{2i\theta_j}$. The critical sheet with these angles has its corners at
\[
x_S=\sum_{j\in S}v_j\qquad\text{and}\qquad y_S=\prod_{j\in S}v_j .
\]
All its facets are inscribed in circles of radius $1$, and folding moves all these circles onto the unit circle \cite[Theorem~1]{OneCircle}. Let $V$ be the space of functions spanned by $e^{i(k-1)u},e^{i(k-3)u},\dots,e^{-i(k-1)u}$. The columns of the matrix $C$ of this sheet are the functions
\begin{equation}\label{columns}
c_a(u)=\prod_{j=1}^{k-1}\sin(u-\theta_{a+j}) ,
\end{equation}
written in a basis of the real functions in $V$, which we order so that the maximal minors are positive. This matrix, or the point of the Grassmannian that it gives, is Galashin's critical point \cite{GalashinC}, and we call it $C_k$. We can take $\lambda_a=e^{i\alpha_a}$ with $\alpha_a=\theta_{a+1}+\dots+\theta_{a+k-1}$, so
\begin{equation}\label{read}
b_a=\theta_{a+k-1}-\theta_a .
\end{equation}
On the folded sheet, the arc of the circle from $I_a$ counterclockwise to $I_{a+1}$ is $2(\theta_{a+k}-\theta_a)$. We also call a sheet critical if a motion and a change of scale take it to one of these.

\section{Only one sheet fits}\label{fitsec}

\begin{theorem}[Only one sheet fits]\label{only}
Suppose that the folded outer corners $y_{I_1},\dots,y_{I_n}$ of a sheet lie on a circle $O$. If no folded corner $y_S$ lies outside $O$, or if none lies inside, then the sheet is critical, and all its folded corners lie on $O$.
\end{theorem}

Here $S$ runs through all sets of $k$ labels, so the corners of all crease patterns count. The corners of one pattern are not always enough. For $n=6$ and $k=3$ there are $34$ crease patterns, and for four of them we found sheets that are not critical, but have no corner outside the circle. One of these patterns has the inner corners $124$, $246$, $256$ and $346$.

The theorem does not say that some sheet fits. If the outline does not belong to a critical sheet, then none does.

The reason is a sum of angles. For each label $a$ there are $n-2$ triangles that stand on sides of the outline, and the angles at their tips have a fixed sum (Figure~\ref{tips}). A tip inside the circle has a larger angle than a tip on the circle, so another tip must have a smaller one, and it lies outside.

\begin{figure}[ht]\centering
\includegraphics[width=.94\linewidth]{tips}
\caption{Why one tip outside means another one inside. The folded outline (gray) with $n=8$ and $k=3$ belongs to a critical sheet. The two triangles are black facets, and their tips are the black tips of one label. Left: on the critical sheet the tips lie on the circle. Right: on another sheet with this outline, the two angles are different, but their sum is the same.}\label{tips}
\end{figure}

\begin{proof}
\emph{The tips.} The side from $I_i$ to $I_{i+1}$ has the labels $J_i=I_i\cap I_{i+1}$ and $F_i=I_i\cup I_{i+1}$ beside it, so
\[
J_i=\{i+1,\dots,i+k-1\}\qquad\text{and}\qquad F_i=\{i,\dots,i+k\} .
\]
Fix a label $a$. If $a\in J_i$, which means $a-k<i<a$, we call $P_i=F_i-a$ a \emph{black tip} of $a$. If $a\notin F_i$, we call $J_i+a$ a \emph{white tip} of $a$. So $a$ has $k-1$ black tips and $n-k-1$ white ones.

The black tips of $a$ and all outer corners are weakly separated from each other. To see this, take two arcs of the circle whose numbers of labels differ by at most one. Then the labels that lie only in the first arc form one arc, and a chord separates them from all others. For two black tips $P_i$ and $P_j$, the labels that belong only to $P_i$ are those that lie in $F_i$ and not in $F_j$. For $P_i$ and an outer corner $I_j$ with $a\in I_j$, the labels that belong only to $P_i$ are those that lie in $F_i$ and not in $I_j$. If $a\notin I_j$, the labels that belong only to $I_j$ are those that lie in $I_j$ and not in $F_i$.

Take a crease pattern that contains all these corners. Its black facet $F_i$, for $a-k<i<a$, has only the three corners $I_i=F_i-(i+k)$, $P_i=F_i-a$ and $I_{i+1}=F_i-i$. Indeed, suppose that $F_i-x$ is another one. If $i<x<a$, then $P_{i+1}$ is in the pattern. Here $i$ and $a$ belong only to $F_i-x$, and $x$ and $i+k+1$ belong only to $P_{i+1}$. They alternate around the circle, and this is not possible. If $a<x<i+k$, the same happens with $P_{i-1}$ and the labels $i-1$, $a$, $x$ and $i+k$.

Now let $a\in I_j$. The white facet $K=I_j-a$ has the corners $I_j=K+a$, $K+(j-1)$ and $K+(j+k)$, and these are neighbors on it, because all labels strictly between $j-1$ and $j+k$, except $a$, are in $K$. If $j<a$, then $K+(j+k)=P_j$. If $j=a$, then $K+(j+k)=I_{j+1}$. In the same way, $K+(j-1)$ is $P_{j-1}$ or, for $j=a-k+1$, it is $I_{j-1}$. So at the corner $I_j$ we meet the black triangle $F_{j-1}$, the white facet $K$ and the black triangle $F_j$, and nothing else. One of the triangles is missing if $j=a$ or $j=a-k+1$. We conclude that the black angles at $I_j$ belong to these triangles only. The angles of the $k-1$ black triangles add up to $(k-1)\pi$. So
\begin{equation}\label{tipsum}
\text{the angles at the black tips of $a$ add up to }(k-1)\pi-\sum_{j:\,a\in I_j}b_j .
\end{equation}
If we replace each set of labels by its complement, white and black change places, and $k$ becomes $n-k$. So there is also a crease pattern in which each white tip of $a$ belongs to a white triangle on a side of the outline, and the angles at the white tips add up to $(n-k-1)\pi-\sum_{j:\,a\notin I_j}w_j$. By Lemma~\ref{all}, the places of the tips do not depend on the crease patterns.

\emph{The circle.} Let $2u_j$ be the arc of $O$ from $y_{I_j}$ counterclockwise to $y_{I_{j+1}}$, so $0<u_j<\pi$. The direction of a chord is that of the tangent in the middle of its arc. So from the side $j-1$ to the side $j$ the direction turns by $u_{j-1}+u_j$, up to multiples of $2\pi$. The sides are $2\lambda_j\lt_j$, so the direction also turns by $b_j+\pi-w_j$. Both numbers lie between $0$ and $2\pi$, so
\begin{equation}\label{arcs}
u_{j-1}+u_j=b_j+\pi-w_j ,\qquad\text{and by \eqref{angles}}\qquad u_1+\dots+u_n=k\pi .
\end{equation}
Consider the black triangle with the tip $P_i$. On the open sheet, its corners $I_{i+1}$, $P_i$, $I_i$ run counterclockwise. The facet is turned over, so on the folded sheet $I_i$, $P_i$, $I_{i+1}$ run counterclockwise. Hence $P_i$ lies on the side of the chord where the arc $2u_i$ is, and a point of this arc sees the chord at the angle $\pi-u_i$. A point on this side sees the chord at a larger angle exactly if it lies inside $O$, and at a smaller one exactly if it lies outside. A white tip lies on the other side of its chord, where the points of the circle see it at the angle $u_i$.

If all tips of $a$ were on $O$, their angles would add up to
\[
\sum_{a-k<i<a}(\pi-u_i)+\sum_{i:\,a\notin F_i}u_i .
\]
By \eqref{arcs} the second sum is $k\pi$ minus the sum of $u_i$ for $a-k\le i\le a$. So the total is $(2k-1)\pi$ minus the sum of $u_{j-1}+u_j$ for $a-k<j\le a$, which are the $j$ with $a\in I_j$. By \eqref{arcs} again, this is $(k-1)\pi-\sum_{a\in I_j}b_j+\sum_{a\in I_j}w_j$, and by \eqref{angles} it is exactly the sum of the angles at the black and the white tips. So the true angles have the same sum as those of points on the circle. If no tip lies outside $O$, then no angle is smaller, and so all tips of $a$ lie on $O$. The same follows if no tip lies inside. This holds for each label $a$.

\emph{The angles.} So all tips lie on $O$, and it remains to show that the sheet is critical. The sets $F_i-x$ with $x\in F_i$ are outer corners or black tips. Any two of them differ in only one label, so they and the outer corners are weakly separated from each other, and there is a crease pattern in which $F_i$ is a facet with $k+1$ corners. On the folded sheet, it is a convex polygon in the circle $O$, and the corners $F_i-x$ run clockwise in the order of $x$. For $i\le x<i+k$, let $2g_x$ be the arc of $O$ from $F_i-(x+1)$ counterclockwise to $F_i-x$. These arcs lead from $I_i$ to $I_{i+1}$, so
\begin{equation}\label{gaps}
u_i=g_i+\dots+g_{i+k-1} .
\end{equation}
At first, $g_x$ may also depend on $i$. For a set $K$ of $k-1$ labels, let $d_K\ne0$ be a real column that all $\tau_e$ with $e\in K$ send to $0$. We call the line through $0$ and $\gamma d_K$ the line of $K$. By Lemma~\ref{all}(d), the chord from $I_i=F_i-(i+k)$ to $F_i-x$ has the direction of $h_{F_i}\cdot\gamma d_{I_i-x}$. This chord turns by $g_x$ if we go from $F_i-(x+1)$ to $F_i-x$. So for $i\le x<i+k-1$, $g_x$ is the angle from the line of $I_i-(x+1)$ to the line of $I_i-x$. The chords that start at the other end, at $I_{i+1}=F_i-i$, turn by the same angles. So for $i<x<i+k$, $g_x$ is also the angle from the line of $I_{i+1}-(x+1)$ to that of $I_{i+1}-x$. But this is what we get for $g_x$ from the facet $F_{i+1}$ and its corner $I_{i+1}$. So $g_x$ does not depend on $i$, and we can continue it by $g_{x+n}=g_x$. The sum of all equations \eqref{gaps} gives $k(g_1+\dots+g_n)=k\pi$. So there are angles $\theta_a$ with $\theta_{a+1}-\theta_a=g_a$ and $\theta_{a+n}=\theta_a+\pi$, and $u_i=\theta_{i+k}-\theta_i$.

The columns $d_{J_i}$ and $c_i$ are proportional, because $\tau_jc_i=0$ for $i<j<i+k$. So the line of $J_i$ is that of $\lambda_i$. Now $I_i-i=J_i$, and if we take away $i+k-1$ instead, we get $J_{i-1}$. Hence the angle from $\lambda_{i-1}$ to $\lambda_i$ is $g_i+\dots+g_{i+k-2}$, first modulo $\pi$. But this sum is smaller than $\pi$, and so is $b_i$. So $b_i=\theta_{i+k-1}-\theta_i$. The numbers $b_i$ and $u_i$ are those of the critical sheet with the angles $\theta_a$, and by \eqref{arcs} so are the $w_i$. They determine both outlines up to motions and scale. So our sheet has the same outline as this critical sheet.

\emph{The matrix.} The last step is that $C$ is determined, too. Fix $a$. The columns $c_{a-k},\dots,c_a$ satisfy one linear relation $\sum_e\rho_ec_e=0$, and we can take $\rho_a=1$. For $a-k<j\le a$ consider the column
\[
\sum_{e=j}^a\rho_ec_e=-\sum_{e=a-k}^{j-1}\rho_ec_e .
\]
If $a<i<j+k$, then $\tau_i$ sends the left side to $0$, and if $j\le i<a$, it sends the right side to $0$. So this column is proportional to $d_{I_j-a}$, and $Q_j=\sum_{e=j}^a\rho_e\lambda_e$ lies on the line of $I_j-a$. This is the line of $\lambda_j$, turned back by $g_j+\dots+g_{a-1}=\theta_a-\theta_j$, which is less than $\pi$. We start with $Q_a=\lambda_a$. Then $Q_j=Q_{j+1}+\rho_j\lambda_j$ has to lie on a known line that does not contain $\lambda_j$, and this determines $\rho_j$, for $j=a-1,\dots,a-k+1$. Finally, $\sum_e\rho_e\lambda_e=0$ determines $\rho_{a-k}$. So $\lambda$ and the angles $\theta_a$ determine all relations between $k+1$ neighboring columns of $C$. These relations span the orthogonal complement of the rows, so they determine the space spanned by the rows. All of this holds for the critical sheet with the angles $\theta_a$ as well, with the same $\lambda$. So our sheet is this critical sheet. All its folded corners lie on one circle, and this is $O$, because it contains the three or more corners of the facet $F_1$.
\end{proof}

\begin{corollary}[How many critical sheets?]\label{unique}
An outline belongs to at most one critical sheet, with one kind of exception: $k$ is odd, $n=2k$, and the folded outline goes back and forth on a segment. In this case, if one critical sheet has the angles $\theta_a$, the others have the angles $\theta_a-(-1)^ac/2$, for the numbers $c$ that keep them in order.
\end{corollary}
\begin{proof}
Consider a critical sheet with the angles $\theta_a$, and let $u_a=\theta_{a+k}-\theta_a$. By \eqref{read}, $\theta_{a+k}-\theta_{a+k-1}=u_a-b_a$. So the outline and the numbers $u_a$ determine the angles up to a common shift, which only turns the sheet. If the folded outline has three different corners, they determine the circle, and with it the numbers $u_a$.

Otherwise the outline goes back and forth between two points, and so $u_a+u_{a+1}=\pi$. If $k$ is even, then all steps in $\theta_{a+nk}-\theta_a=k\pi$, from $a$ to $a+k$ and so on, have the same size $u_a$. So $nu_a=k\pi$ for all $a$. Hence all $u_a$ are $\pi/2$, and the angles are determined as before. If $k$ is odd, then $u_{a+k}=\pi-u_a$. So $\theta_{a+2k}-\theta_a=u_a+u_{a+k}=\pi$, and this means $n=2k$. Let $\theta'_a$ be the angles of another critical sheet with this outline. By \eqref{read}, the difference $\theta'_a-\theta_a$ has the periods $k-1$ and $2k$, so it has the period $2$. Up to a common shift, it is $-(-1)^ac/2$ for some number $c$. Conversely, this change keeps the $b_a$, and it changes $u_a$ to $u_a+(-1)^ac$. So the outline still goes back and forth, its sides $2\sin u_a$ still have the same length for all $a$, and the $w_a$ in \eqref{arcs} stay the same. So up to scale, it is the same outline.
\end{proof}

A regular hexagon with $k=3$ is of this kind. Its folded outline is a diameter of the unit circle, and all sheets with this outline are critical.

\section{The closest sheet}\label{closesec}

Most outlines do not belong to a critical sheet. Up to motions and scale, outlines have $3n-7$ parameters, and critical sheets have $n-1$. Which sheet with a given outline comes closest to a critical one?

\paragraph{Tension.} Fold the sheet, and push a needle through all its layers at the point $p$. The \emph{radius} of a corner is $r_S=\abs{y_S-p}$. If all corners of a crease pattern have the same radius, the sheet is critical \cite[Proposition~2 and the third remark after Theorem~5]{OneCircle}. Now cut the facets of the open sheet into triangles, without new corners. Let $r$ be the function on the open sheet that has the value $r_S$ at each corner $S$ and is linear on each triangle. The \emph{tension} is the average of its squared slope,
\[
W=\frac1{\text{area}}\int\abs{\nabla r}^2 .
\]
It is $0$ exactly if the sheet is critical and the needle is at the center of its circle. It does not change with the scale of the sheet. If the needle moves far away, $W$ tends to $1$, because folding keeps all lengths on a facet. By the cotangent formula \cite{Duffin,PP},
\begin{equation}\label{cotangent}
\text{area}\cdot W=\hf\sum_{\text{triangles}}\ \sum_{\text{sides}}\ \cot(\text{opposite angle})\;(r_S-r_T)^2 ,
\end{equation}
where $S$ and $T$ are the ends of the side. In general the tension depends on the crease pattern, and on how the facets are cut.

\begin{theorem}[The closest sheet]\label{closest}
Let $3\le k\le n-3$. Take a critical sheet whose circle has the radius $1$ and the center $p_0$.
\begin{parts}
\item Let the sheet and the needle move smoothly, and let them start at the critical sheet and at $p_0$. Let $\rho_S$ be the speed of the radius $r_S$ at the start. After the time $\varepsilon$,
\[
\text{area}\cdot W=\varepsilon^2E+O(\varepsilon^3),\qquad E=\hf\sum_{\text{facets}}\ \sum_{\text{sides}}\ \cot u\;(\rho_S-\rho_T)^2 .
\]
Here $2u$ is the arc that the side cuts off from the circle of the facet, on the side without other corners. The number $E$ is the same for all crease patterns and all ways to cut the facets.
\item Suppose that the outline stays fixed and is not one of the exceptions in Corollary~\ref{unique}. Then $E>0$, unless the sheet and the needle both have speed $0$.
\item Suppose that the outline is not one of the exceptions, and fix a crease pattern and a way to cut its facets. Then there is exactly one closest sheet nearby for each outline that is close enough to this one: near the critical sheet and $p_0$, the tension $W$ has exactly one stationary point, and it is a local minimum. If the outline moves by $\delta$, the closest sheets of two crease patterns differ by at most a constant times $\delta^2$.
\end{parts}
\end{theorem}

\begin{figure}[ht]\centering
\includegraphics[width=\linewidth]{curves}
\caption{The square root of the tension, sampled along the interval of sheets with one outline of six corners and $k=3$. There is one curve for each of the $34$ crease patterns, and a dot marks its lowest sampled value. For each sheet, the needle is at the best place that we found. Left: a critical outline. All curves reach $0$ at the critical sheet. Middle: the outline is moved a little. The lowest points almost agree, as Theorem~\ref{closest} says. Right: an outline chosen at random. Now they disagree.}\label{curves}
\end{figure}

So to first order, all crease patterns agree on the closest sheet (Figure~\ref{curves}). The proof rests on a relation between the six corners of a square move. Leave out $S$, and write $y_{ab}$ for $y_{S+a+b}$. For each sheet there is a number $w$ with $0<w<1$ such that, for every point $p$,
\begin{equation}\label{product}
(y_{ac}-p)(y_{bd}-p)=w\,(y_{ab}-p)(y_{cd}-p)+(1-w)\,(y_{bc}-p)(y_{da}-p) .
\end{equation}

\begin{proof}[Proof of \eqref{product}]
The columns $Z\in\C^k$ with $\tau_iZ=f_i$ for all $i\in S$ are $Z_0+\zeta_1d_1+\zeta_2d_2$, with two real columns $d_1,d_2$ and complex numbers $\zeta_1,\zeta_2$. For the four labels $i=a,b,c,d$ let $t_i=(\tau_id_1,\tau_id_2)$ and $h_i=f_i-\tau_iZ_0$. Then $Z_{S+i+j}$ is the column for which $\zeta$ solves the two equations $t_i\zeta=h_i$ and $t_j\zeta=h_j$. Let $\langle ij\rangle$ be the determinant of the rows $t_i$ and $t_j$. By Cramer's rule, $y_{ij}-p=D_{ij}/\langle ij\rangle$, where
\[
D_{ij}=(\gamma Z_0-p)\langle ij\rangle+h_is_j-h_js_i
\]
and $s_j$ is a linear function of $t_j$. So both $\langle ij\rangle$ and $D_{ij}$ are alternating bilinear forms in the triples $(t_i,h_i)$. In three variables, every such form is a determinant of two linear functions, and so it satisfies the Pl\"ucker relation $D_{ac}D_{bd}=D_{ab}D_{cd}+D_{ad}D_{bc}$. The relations for $D$ and for $\langle ij\rangle$ together give \eqref{product}, with
\[
w=\frac{\langle ab\rangle\langle cd\rangle}{\langle ac\rangle\langle bd\rangle}\qquad\text{and}\qquad1-w=\frac{\langle ad\rangle\langle bc\rangle}{\langle ac\rangle\langle bd\rangle} .
\]
Up to a common factor and a sign, $\langle ij\rangle$ is the minor for the labels $S+i+j$ of the matrix with the rows $\tau_i$. The sign is a product of two signs, one for $i$ and one for $j$, so it cancels in the fractions. The minors are positive, so $0<w<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{closest}]
(a) At the start all radii are $1$. So in \eqref{cotangent} the differences of radii are $\varepsilon(\rho_S-\rho_T)+O(\varepsilon^2)$, and we can use the angles of the critical sheet. There, each triangle is inscribed in a circle, so the angle opposite to a side is half of the arc on the other side of it. If a side of the triangle is a cut through a facet, the two triangles there have the angles $u$ and $\pi-u$, and their cotangents cancel. So the way of cutting does not matter, and $E$ is as claimed. At a crease, the two circles are exchanged by a half turn around the middle of the crease, so both facets have the same $u$.

It remains to compare the crease patterns before and after a square move, with $S+a+c$ and $S+b+d$. Leave out $S$ again, and let $A,B,G,D$ be the halves of the arcs from $v_a$ to $v_b$, from $v_b$ to $v_c$, from $v_c$ to $v_d$ and from $v_d$ to $v_a$, so $A+B+G+D=\pi$. Before the move, the corner $ac$ is joined to its neighbors $ab$, $bc$, $cd$, $da$ by creases with $u=B$, $A$, $D$, $G$. After the move, $bd$ is joined to them by creases with $u=D$, $G$, $B$, $A$. The move also cuts triangles off from facets, or adds them. By the rule for cuts, this changes the terms that belong to two neighbors of the moving corner. It adds
\[
\cot(A+B)\bigl[(\rho_{ab}-\rho_{bc})^2-(\rho_{cd}-\rho_{da})^2\bigr]+\cot(B+G)\bigl[(\rho_{da}-\rho_{ab})^2-(\rho_{bc}-\rho_{cd})^2\bigr] .
\]
For example, before the move the black facet $S+a+b+c$ has the corner $ac$ between $ab$ and $bc$, and the move cuts off the triangle of these three corners. If other corners are left, there is a new side from $ab$ to $bc$ with $u=A+B$. If not, an old side with $u=\pi-A-B$ is gone. In both cases, this adds $\hf\cot(A+B)(\rho_{ab}-\rho_{bc})^2$. In the same way, the white facet $S+b$ gets the new corner $bd$ between $ab$ and $bc$, and this adds the same amount.

Let $\sigma=\cot A+\cot B+\cot G+\cot D$. Since $A+B+G+D=\pi$, this is positive, and
\[
\sigma\cot(A+B)=\cot A\cot B-\cot G\cot D ,
\]
and the same with $A,B,G,D$ moved around. Let $m_{ac}$ and $m_{bd}$ be the averages of $\rho_{ab}$, $\rho_{bc}$, $\rho_{cd}$ and $\rho_{da}$ with the weights $\cot B,\cot A,\cot D,\cot G$ and $\cot D,\cot G,\cot B,\cot A$, each divided by $\sigma$. If we complete the squares, all terms with neighbors cancel, and we get
\begin{equation}\label{moved}
E_{\text{after}}-E_{\text{before}}=\sigma(\rho_{bd}-m_{bd})^2-\sigma(\rho_{ac}-m_{ac})^2 .
\end{equation}
So we have to show that the corner $ac$ is above the average of its neighbors by as much as $bd$ is below its average, that is, $\rho_{ac}+\rho_{bd}=m_{ac}+m_{bd}$. This follows from \eqref{product}. On the critical sheet, with $p=p_0$, the three products in \eqref{product} are the same number, because each corner is the product of the $v_j$ for its labels. We divide by this number, take the derivative, and keep the real part. The derivative of $w$ drops out, and
\[
\rho_{ac}+\rho_{bd}=w\,(\rho_{ab}+\rho_{cd})+(1-w)\,(\rho_{bc}+\rho_{da}) .
\]
On the critical sheet, \eqref{product} for another point $p$ gives $(v_a-v_c)(v_b-v_d)\,w=(v_a-v_b)(v_c-v_d)$, so
\[
w=\frac{\sin A\,\sin G}{\sin(A+B)\,\sin(B+G)}=\frac{\cot B+\cot D}\sigma ,
\]
and this is the weight of $ab$ and of $cd$ in $m_{ac}+m_{bd}$. So $E$ is the same before and after the move. Square moves connect all crease patterns.

(b) By (a), $E$ is the integral of the squared slope of the function that is linear on each triangle of the critical sheet and has the values $\rho_S$. So $E=0$ means that all $\rho_S$ have the same value $\rho$, first for one crease pattern, and then for all of them, because they share the outer corners. The outer corners do not move. So $\rho$ is minus the part of the speed $\dot p$ of the needle in the direction of $y_{I_a}-p_0$, for all $a$. If the folded outline has three different corners, this gives $\dot p=0$ and $\rho=0$, because an equation $\alpha\cos\varphi+\beta\sin\varphi=\rho$ has at most two solutions $\varphi$ unless it is trivial. If it has only two corners and $\dot p\ne0$, then the needle moves along the line in the middle between them.

In all cases, up to an error of order $\varepsilon^2$, the folded corners stay on a circle around the needle. So we can repeat the last two steps of the proof of Theorem~\ref{only} with this error. The arcs $2g_x$ do not depend on $i$, up to an error of order $\varepsilon^2$. Let $\dot u_a$ and $\dot g_a$ be the speeds of $u_a$ and $g_a$. The $b_a$ do not move, so
\[
\dot g_a+\dots+\dot g_{a+k-1}=\dot u_a\qquad\text{and}\qquad\dot g_a+\dots+\dot g_{a+k-2}=0 .
\]
If $\dot p=0$, all $\dot u_a$ are $0$. So all $\dot g_a$ are $0$, and then all relations between neighboring columns of $C$ have the speed $0$. So the sheet has the speed $0$. If $\dot p\ne0$, the arcs between the two corners change, and $\dot u_a=(-1)^ac$ with $c\ne0$. The difference of the two equations gives $\dot g_{a+k-1}=(-1)^ac$. By the second equation, $k-1$ neighboring $\dot g_a$ with alternating signs add up to $0$, so $k$ is odd. By the proof of Corollary~\ref{unique}, $n=2k$, and the outline is one of the exceptions.

(c) Near the critical sheet, the outline together with coordinates $q$ for the sheets with this outline and for the needle form a smooth coordinate system. In these coordinates, $\text{area}\cdot W$ is a smooth function, and by (a) its terms of second order are the same for all crease patterns, while those of lower order are $0$. By (b), the second derivative in the directions of $q$ is positive definite at the critical sheet. So for each outline nearby there is exactly one stationary point $q$ close to the critical one, by the implicit function theorem. It is a minimum, it depends smoothly on the outline, and its first derivative depends only on the terms of second order. (The area depends only on the outline.)
\end{proof}

\paragraph{Springs.} We can read $E$ as the energy of springs along the creases and the outline, between the radii of their ends. The strength $\cot u$ of a spring depends on its arc. It is negative if the arc is longer than a half circle, and then the spring pushes the two radii apart. The strengths matter. In our tests with springs of equal strength, the closest sheets of different crease patterns differed already to first order, typically by about a quarter of the way that they went.

\paragraph{Far from critical outlines} the crease patterns disagree. For $n=6$ and $k=3$ the sheets with one outline form an interval, and Figure~\ref{curves} shows the tension along it, for all $34$ crease patterns. We tried $120$ random outlines, with $103$ sampled sheets for each: $81$ equally spaced ones, and more of them near the ends of the interval, where the sheet degenerates, the closest at $10^{-7}$ of its length. On average, $29$ of the $34$ patterns had their lowest tension at the first or the last sample, and for $98$ of the outlines both of these occurred. So it seems that most of these patterns have no closest sheet at all. But samples do not decide this.

\section{The best explanation}\label{bestsec}

The third way to recognize a critical sheet uses only its matrix $C$, and it works for all $k$ with $1\le k\le n-1$. We take angles $\theta_1<\dots<\theta_n<\theta_1+\pi$ as before, with the critical point $C_k$. Let $\Gr_{>0}(k,n)$ be the positive Grassmannian: its points are the real $k\times n$ matrices with positive maximal minors $\Delta_S(C)$, up to a change of the basis of the rows.

\paragraph{An experiment.} Let $m_S$ be positive numbers, one for each set $S$ of $k$ labels. The experiment draws one set of $k$ labels. A point $C$ of the positive Grassmannian predicts the probabilities
\[
P_C(S)=\frac{m_S\,\Delta_S(C)}{\sum_Tm_T\,\Delta_T(C)} .
\]
Now take ideal data in which only intervals occur: the set $I_i=\{i,\dots,i+k-1\}$ has the frequency $\omega_i/\pi$, where $\omega_i=\theta_{i+k}-\theta_{i+k-1}$. This is the share of the circle between $v_{i+k-1}$ and $v_{i+k}$. So the frequencies are positive and add up to $1$, but they need not be fractions. Which $C$ explains these data best? The usual answer is the point where the likelihood
\[
\prod_{i=1}^nP_C(I_i)^{\omega_i/\pi}
\]
is largest.

The numbers $m_S$ are as follows. For each $i$, the functions $c_a$ with $a\in I_i$ in \eqref{columns} form a basis of $V$. Let $\beta_{i,a}$ be the dual basis: the linear functions on $V$ with $\beta_{i,a}(c_a)=1$ and $\beta_{i,a}(c_b)=0$ for all other $b\in I_i$. We average over all $i$. Let $M$ be the $k\times n$ matrix with the columns
\begin{equation}\label{average}
m_a=\sum_{i:\,a\in I_i}\frac{\omega_i}\pi\,\beta_{i,a}
\end{equation}
in the dual of the basis that we use for $C_k$, and let $m_S=\Delta_S(M)$. For $k=1$ this gives $m_a=\omega_a/\pi$. For larger $k$, the entries of $M$ are integrals of splines, as Appendix~\ref{splines} explains.

\begin{theorem}[The best explanation]\label{best}
\begin{parts}
\item All numbers $m_S$ are positive.
\item On $\Gr_{>0}(k,n)$, the likelihood has exactly one stationary point. This is the critical point $C_k$, and the likelihood is largest there.
\end{parts}
\end{theorem}

The numbers $m_S$ are made in such a way that $C_k$ is a stationary point. The content of the theorem is that they are positive, so that there is such an experiment, and that there is no other stationary point. The second part would hold for all positive numbers $m_S$, and the reason is that the data consist of intervals. For data with other sets, the likelihood can have several stationary points, already on $\Gr_{>0}(2,4)$ \cite{Friedman}. For $k=1$ the theorem is the inequality between the arithmetic and the geometric mean, with the weights $\omega_a/\pi$.

\begin{proof}
Part (a) is shown in Appendix~\ref{splines}.

(b) \emph{A stationary point.} For each $i$, the sum of $c_a\otimes\beta_{i,a}$ over $a\in I_i$ is the identity of $V$, and the weights $\omega_i/\pi$ add up to $1$. So $C_kM\T=1$. By the Cauchy--Binet formula, $\sum_Sm_S\Delta_S(C)=\det(CM\T)$, so up to a constant the logarithm of the likelihood is
\[
\ell(C)=\sum_i\frac{\omega_i}\pi\log\Delta_{I_i}(C)-\log\det(CM\T) .
\]
Let $C$ start at $C_k$, and let its columns have the speeds $\dot c_a$. Then $\log\Delta_{I_i}(C)$ has the speed $\sum_{a\in I_i}\beta_{i,a}(\dot c_a)$, and $\log\det(CM\T)$ has the speed $\sum_am_a(\dot c_a)$. By \eqref{average}, the two terms of $\ell$ have the same speed.

\emph{No other one.} Take a crease pattern, and the graph with one vertex in every facet and one edge through every side. A matching of this graph chooses one side for every facet, and its boundary is a set of $k$ labels. (See below for the details.) By a theorem of Postnikov, positive weights $e^{x_e}$ on the edges give all points of $\Gr_{>0}(k,n)$: up to a common factor, the minor $\Delta_S$ is the sum of $e^{x(A)}$ over all matchings $A$ with the boundary $S$, where $x(A)$ is the sum of $x_e$ over $e\in A$. Two systems of weights give the same point exactly if one comes from the other by positive factors at the vertices, where the factor at a vertex multiplies the weights of all its edges \cite[Theorem~12.7]{Postnikov}, \cite[Section~3]{MS}. So the numbers $x_e$, up to a linear subspace, are coordinates on $\Gr_{>0}(k,n)$. In these coordinates
\[
\ell=\sum_i\frac{\omega_i}\pi\log\Delta_{I_i}-\log\sum_Am_{\partial A}\,e^{x(A)} ,
\]
where $\partial A$ is the boundary of $A$. An outer corner is the boundary of only one matching \cite[Proposition~5.13]{MS}. So the first term is linear. If we move the $x_e$ with constant speeds, the second derivative of the last logarithm is the variance of the speed of $x(A)$, where $A$ is drawn with probabilities proportional to the terms of the sum. It is positive, unless all $x(A)$ have the same speed. But then all minors grow by the same factor, and the point does not move. So $\ell$ is strictly concave in these coordinates, and it has at most one stationary point, which is its maximum.
\end{proof}

To compare the sheets with one outline, we have to fix the factors of the columns. If we choose them so that all $\lambda_a$ have length $1$, as in $C_k$, then among all sheets with this outline the critical one has the largest likelihood.

\paragraph{Chances are arcs.} The experiment can draw more than a set of labels. Take a crease pattern. A \emph{matching} $A$ is a set of sides such that each facet has exactly one of them. Its \emph{boundary} $\partial A$ consists of the labels $a$ for which the outer side from $I_a$ to $I_{a+1}$ is in $A$ and belongs to a white facet, or is not in $A$ and belongs to a black facet. This is a set of $k$ labels. Let positive weights on the sides give the point $C_k$, as in the proof above. For example, we can take the length of each side as its weight, but $1$ for the outer sides of white facets \cite[(1.2)]{GalashinC}. If we draw the matching $A$ with a probability proportional to $m_{\partial A}$ times the product of its weights, then its boundary is a set drawn with the probabilities $P_{C_k}(S)$.

\begin{figure}[ht]\centering
\includegraphics[width=.97\linewidth]{direction}
\caption{A point $z$ of the circle chooses one side in every facet. Left: the circle of the white facet with the labels $1$, $3$, $5$ and $6$ at its corners. The arc that contains $z$ belongs to the side from $5$ to $6$. Right: the choices of all facets. In a black facet we look in the opposite direction. The two facets at a crease make the same choice, so each facet is matched to a neighbor or to the outside. If $z$ is a random point of the circle, a side is chosen with a chance equal to the length of its arc, divided by $2\pi$.}\label{direction}
\end{figure}

\begin{theorem}[Chances are arcs]\label{chances}
Let $2u$ be the arc that a side cuts off from the circle of its facet on the critical sheet, on the side without other corners.
\begin{parts}
\item If we draw a matching as above, this side is used with the probability $u/\pi$.
\item Let $z$ be a random point of the unit circle, with the uniform distribution. We ignore the finitely many ends of arcs. Choose in each white facet $K$ the side whose arc contains $x_K+z$, and in each black facet $L$ the side whose arc contains $x_L-z$. (Here $x_K$ and $x_L$ are the centers of the circles.) These sides form a matching, and it uses each side with the probability $u/\pi$. If $z$ lies between $v_{i+k-1}$ and $v_{i+k}$, its boundary is $I_i$.
\end{parts}
\end{theorem}
\begin{proof}
(b) On the open critical sheet, the corner $K+a$ is at $x_K+v_a$ and the corner $L-a$ at $x_L-v_a$. The two circles at a crease are exchanged by a half turn, which takes $x_K+z$ to $x_L-z$. The two facets lie on different sides of the crease, so the arcs without other corners are exchanged, too. So both facets choose the crease, or none of them does, and we have a matching. The probability is the length of the arc divided by $2\pi$. The outer side from $I_a$ to $I_{a+1}$ has its ends at the labels $a$ and $a+k$. If it belongs to a white facet, the arc without other corners goes from $v_a$ to $v_{a+k}$. If it belongs to a black facet, it is the other arc. In both cases $a\in\partial A$ means that $z$ lies between $v_a$ and $v_{a+k}$. For $z$ between $v_{i+k-1}$ and $v_{i+k}$, this holds for $i\le a\le i+k-1$.

(a) At the stationary point $C_k$, the derivative of $\ell$ by $x_e$ is $0$. In the first term of $\ell$, it is the sum of $\omega_i/\pi$ over all $i$ for which the only matching with the boundary $I_i$ uses the side $e$. By (b), this is the probability that a random point $z$ chooses $e$, which is $u/\pi$. In the second term, the derivative is the probability that the random matching uses $e$.
\end{proof}

For infinite sheets whose facets are inscribed in circles of one size, Kenyon found that each edge is used with the probability $u/\pi$ \cite[Section~10]{Kenyon}. Theorem~\ref{chances}(a) is the same rule for a finite sheet, if the matchings get the additional weights $m_{\partial A}$ at the outline.

\paragraph{The amplituhedron.} Let $Z$ be a real matrix with $k+m$ rows, $n$ columns and positive maximal minors. The amplituhedron is the image of the nonnegative Grassmannian under the map that takes $C$ to the point $CZ\T$ of $\Gr(k,k+m)$ \cite{AHT}. How can one single out a point among all points with the same image?

\begin{corollary}[The best point over its image]\label{image}
Suppose that the rows of $M$ are linear combinations of the rows of $Z$. Among all points of $\Gr_{>0}(k,n)$ with the same image as $C_k$, written as matrices with $CZ\T=C_kZ\T$, the product $\prod_i\Delta_{I_i}(C)^{\omega_i}$ is largest at $C_k$, and only there. If $m$ is even and $k+m\le n$, there are such matrices $Z$ with positive maximal minors.
\end{corollary}
\begin{proof}
If $CZ\T=C_kZ\T$, then also $CM\T=C_kM\T$, and so the last term of $\ell$ is the same for all these points. The first claim follows from Theorem~\ref{best}. For the second one see Appendix~\ref{splines}.
\end{proof}

For $m=4$ this is related to sheets. Take a critical sheet with $k\ge3$. The sheets with its outline correspond to points of $\Gr(k-2,n)$ with the same image, and the critical one corresponds to the critical point $C_{k-2}$ for the angles $\theta'_a=\theta_{a+1}$, up to positive factors of the columns \cite[Theorem~5]{OneCircle}. Take the matrix $Z$ from Appendix~\ref{splines} for this point. Its rows are those of $M$, up to a change of the basis, and four more. Up to constants and the same positive factors of the columns, these four are the real and the imaginary parts of $\lambda_a$ and of $x_{J_a}\lambda_a$, where $x_{J_a}=v_{a+1}+\dots+v_{a+k-1}$. These are the momentum twistors of the sheet.

\section{Is there another tension?}\label{othersec}

Far from critical outlines, the tension of Section~\ref{closesec} depends on the crease pattern. Is there another one that does not? We answer this for tensions that are sums over the facets. The answer depends on what a facet may know about its corners. The proofs are in Appendix~\ref{sums}.

\paragraph{Without names.} Let $X$ be the plane without finitely many points, the needles. A \emph{rule} consists of two functions $f_w$ and $f_b$. They give each strictly convex polygon with corners in $X$ a number that depends smoothly on the corners. (There may be needles inside the polygon.) Take a sheet and a crease pattern whose folded corners all lie in $X$. The \emph{total} is the sum of $f_w$ over the white facets and of $f_b$ over the black ones, as they lie on the folded sheet. The rule \emph{ignores the pattern} for $n$ and $k$ if for every sheet with these $n$ and $k$, all such crease patterns have the same total. For the open sheet we use the same words, with the open corners.

Many quantities are of this kind, for example the integral of a smooth function of the place over the sheet. If all facets are triangles, $\text{area}\cdot W$ is of this kind, too, for each place of the needle.

\begin{theorem}[Without names, the total sees only the outline]\label{nameless}
\begin{parts}
\item Let $2\le k\le n-2$. If a rule ignores the pattern for $n$ and $k$, then its total depends only on the open and the folded outline. This holds for rules on the folded sheet and for rules on the open sheet.
\item Let $3\le k\le n-3$. The rules on the folded sheet that ignore the pattern are exactly
\[
f_b(Q)=\varphi(Q)+\sum_qj_b(q)\frac{\angle_q}{2\pi}\qquad\text{and}\qquad f_w(Q)=\eta\cdot\text{area}(Q)-\varphi(Q)+\sum_qj_w(q)\frac{\angle_q}{2\pi} ,
\]
for black polygons $Q$ with at most $k+1$ corners and white ones with at most $n-k+1$ corners. Here $q$ runs through the corners of $Q$, and $\angle_q$ is the angle there. The numbers $\eta$ and $j_w(q)+j_b(q)$ do not depend on $q$ and $Q$. There is a function $g$ with $g(T,S)=-g(S,T)$ such that $\varphi(Q)$ is the sum of $g(S,T)$ over the sides of $Q$, counterclockwise from $S$ to $T$. On the open sheet, $f_w$ has $+\varphi(Q)$ in place of $-\varphi(Q)$.
\end{parts}
\end{theorem}

So such a rule cannot single out a sheet, if it always ignores the pattern: all sheets with one outline get the same number (Figure~\ref{totals}, left). Part (b) shows why. The numbers $g$ cancel at every crease. At every inner corner the white angles add up to $\pi$, and so do the black ones. And the two outlines give the area of the white facets, because the open outline has the area of all facets, and the folded one has the area of the white facets minus that of the black ones.

The theorem does not cover rules that use more than these places: the names of the corners, the outline, or the open and the folded places at once. It also does not cover numbers that are not sums over the facets.

\begin{figure}[ht]\centering
\includegraphics[width=.86\linewidth]{totals}
\caption{Totals that ignore the crease pattern, sampled along the interval of sheets with one outline of six corners and $k=3$. Left: a rule without names, for the random outline of Figure~\ref{curves}. All $34$ crease patterns and all sheets have the same total. Right: rules with names, as changes from their values at the critical sheet, for the critical outline of Figure~\ref{curves}. The four solid curves are the rules of Theorem~\ref{balanced}(a). They are level at the critical sheet (dotted line). For the dashed curve, the numbers $\nu_i$ were chosen without a plan.}\label{totals}
\end{figure}

\paragraph{With names.} Each corner has a name, its set of labels. Rules that use the names can ignore the pattern and still tell sheets with the same outline apart. Give each label $i$ a real number $\nu_i$. Let each white facet $K$ with the corners $K+a_1,\dots,K+a_m$, in their cyclic order, count
\begin{equation}\label{strand}
\sum_{j=1}^m(\nu_{a_{j+1}}-\nu_{a_j})\log(\text{length of the side from $K+a_j$ to $K+a_{j+1}$}) ,
\end{equation}
where $a_{m+1}=a_1$, and let the black facets count nothing.

\begin{theorem}[With names, there are others]\label{named}
\begin{parts}
\item Let $2\le k\le n-2$. The total of \eqref{strand} is the same for all crease patterns of a sheet. We write it as $\sum_i\nu_i\sigma_i$, and we call $\sigma_1,\dots,\sigma_n$ the \emph{strand numbers} of the sheet. Their sum is $0$.
\item Between two sheets with the same $\lambda$ and $\lt$, the total $\sum_i\nu_i\sigma_i$ changes by as much as
\[
\sum_{a=1}^n(\nu_{a+k}-\nu_{a+k-1})\log\Delta_{I_a} .
\]
Here labels are counted modulo $n$.
\item Let $3\le k\le n-3$. If the total is the same for all sheets with the same outline, and this is true for every outline, then all $\nu_i$ are equal.
\end{parts}
\end{theorem}

So for $3\le k\le n-3$ there are $n-1$ independent rules of this kind, if we compare them on all outlines. They come from the theory of integrable systems, see Section~\ref{known}. Critical sheets have a special place among them.

\begin{theorem}[Critical sheets are balanced for four rules]\label{balanced}
Let $3\le k\le n-3$, and take the critical sheet with the angles $\theta_a$, so $v_i=e^{2i\theta_i}$.
\begin{parts}
\item Among all sheets with its outline, this sheet is a stationary point of $\sum_i\nu_i\sigma_i$ exactly if there are a real number $\alpha_0$ and complex numbers $\alpha_1$ and $\alpha_2$ with
\[
\nu_i=\alpha_0+\mathrm{Re}(\alpha_1v_i+\alpha_2v_i^2)\qquad\text{for all }i .
\]
\item If all gaps $\theta_{i+1}-\theta_i$ are equal to $\pi/n$, then for no choice of the $\nu_i$ this sheet is a strict local minimum.
\end{parts}
\end{theorem}

The constant $\alpha_0$ changes nothing, because the strand numbers add up to $0$. So there are four independent rules for which the critical sheet is balanced: if we change it a little and keep its outline, the total does not change to first order. What about other sheets? The sheets with one outline have $(k-2)(n-k-2)$ dimensions, so each of the $n-1$ rules has this many slopes at a given sheet, and they depend linearly on the rule. So the rules for which this sheet is balanced form a space of dimension at least $\max\{0,\,n-1-(k-2)(n-k-2)\}$. For $k=3$ and $k=n-3$ this is also four. For $4\le k\le n-4$ it is less, and it can be zero. The random sheets that we tested were not balanced for more rules than they had to be. By part (b), balanced need not mean best.

\paragraph{Spirals and inverted sheets.} Critical sheets are not the only ones that are balanced for four rules. Here are two ways to get others (Figure~\ref{spirals}). For the first one, take angles as before and a complex number $\beta$ with $0<\abs\beta<1$. For a set $S$ of labels, let $E_S$ be the product of the numbers $1/(1-\beta v_j)$ with $j\in S$. The \emph{spiral sheet} has its corners at
\begin{equation}\label{spiral}
x_S=\frac{E_S-1}\beta\qquad\text{and}\qquad y_S=E_S\prod_{j\in S}v_j .
\end{equation}
For $\beta\to0$ they go to the corners of the critical sheet with the same angles. In a critical sheet, all facets are inscribed in circles of one size. In a spiral sheet, each label changes the size by a factor of its own.

For the second one, take any sheet, and shift the open sheet so far that $\abs{x_S}>\abs{y_S}$ at all corners of a crease pattern. The \emph{inverted sheet} has these corners at
\begin{equation}\label{inverted}
\frac{\overline{x_S}}{\abs{x_S}^2-\abs{y_S}^2}\qquad\text{and}\qquad\frac{y_S}{\abs{x_S}^2-\abs{y_S}^2} .
\end{equation}

\begin{theorem}[Spirals and inverted sheets]\label{more}
\begin{parts}
\item Let $2\le k\le n-2$. The places \eqref{spiral} are the corners of a sheet. A black facet $L$ is inscribed in a circle of radius $\abs{E_L}$, and a white facet $K$ in one of radius $\abs{E_K}/(1-\abs\beta^2)$.
\item Let $3\le k\le n-3$. Among all sheets with its outline, the spiral sheet is a stationary point of $\sum_i\nu_i\sigma_i$ exactly if there are a real number $\alpha_0$ and complex numbers $\alpha_1$ and $\alpha_2$ with
\[
\nu_i=\alpha_0+\mathrm{Re}\Bigl(\alpha_1v_i+\frac{\alpha_2v_i^2}{1-\beta v_i}\Bigr)\qquad\text{for all }i .
\]
\item Let $2\le k\le n-2$, and suppose that $\abs{x_S}>\abs{y_S}$ at all corners of a crease pattern of a sheet. Then the places \eqref{inverted} form a sheet with this crease pattern. The two sheets are stationary points of $\sum_i\nu_i\sigma_i$ for the same numbers $\nu_i$, each among the sheets with its own outline.
\end{parts}
\end{theorem}

So spiral sheets are balanced for four independent rules, and inverted critical sheets for the four rules of the critical sheet. We do not claim that this list is complete.

\begin{figure}[ht]\centering
\includegraphics[width=.78\linewidth]{spirals}
\caption{Three sheets with the same crease pattern, open (above) and folded flat (below). Left: a critical sheet. The circles through the corners of its facets have one size, and all folded corners lie on one circle (dashed). Middle: a spiral sheet with the same angles. Here the size changes from facet to facet. Right: the critical sheet, inverted. The orange lines are the folded outlines. Each of these sheets is balanced for four independent rules. Here $n=8$ and $k=4$.}\label{spirals}
\end{figure}

\paragraph{Other rules with names.} Are there more rules with names? For $n=6$ and $k=3$ we gave each side of a white facet a function of its own of its two ends, a combination of $16$ simple functions, one of them the logarithm of the length. We solved the linear equations for all combinations that ignore the pattern on random sheets. Only the strand numbers told sheets with the same outline apart.

\paragraph{Scattering amplitudes.} The strand numbers also occur in physics. In planar $\mathcal N=4$ super Yang--Mills theory, scattering amplitudes come from integrals over the matrices $C$ that belong to one outline \cite{ACCK}, and the sheets are the positive ones among these matrices \cite{Galashin}. Ferro, {\L}ukowski and Staudacher study a version of these integrals with a parameter for each label \cite[(13) and (14)]{FLS}; see also \cite{BHLY}. By Theorem~\ref{named}(b), its additional factor on the sheets with one outline is a constant times $\exp\sum_i\nu_i\sigma_i$, where the $\nu_i$ are these parameters. So if they are as in Theorem~\ref{balanced}(a), the critical sheet is a stationary point of this factor. The integrals have other factors as well, and we do not study them here.

\section{What is known, and what is open}\label{known}

The crease patterns, their moves and their tilings are from \cite{OPS}. The sheets, their angles and their construction are Galashin's \cite{Galashin}, and critical points are, too \cite{GalashinC}. Sheets that fold flat were studied before in the dimer model \cite{KLRR,CLR}. That one radius means critical is in \cite{OneCircle}, for the corners of a single crease pattern.

In Section~\ref{closesec}, the sum $E$ with the weights $\cot u$ is the energy of the discrete Laplace operator that belongs to a critical sheet \cite{Duffin,Kenyon}. Bobenko and Suris studied when such energies do not change under moves like ours, for functions that are in balance at every corner \cite{BobenkoSuris}. For them, both squares in \eqref{moved} are $0$. The speeds of the radii are not in balance in general, but the two squares are equal.

The argument for a single stationary point in Section~\ref{bestsec} is well known; see \cite[Claim~4]{AHL}, where it is used for scattering equations. Maximum likelihood on Grassmannians is studied in \cite{Friedman}. The splines in Appendix~\ref{splines} are the trigonometric splines of \cite{LycheWinther}, and inserting knots into them is described in \cite{KLNS}. Determinants of periodic polynomial splines are studied in \cite{LMSS}.

The strand numbers of Section~\ref{othersec} are known in the theory of integrable systems. For a single square move, that they do not change is the content of conservation laws of the Schwarzian KP equation \cite[Theorem~1]{FNR}, and the closure relation of Lobb and Nijhoff is of this kind \cite{LN}. The exponents in Theorem~\ref{named}(b) are those of \cite{FLS}.

That sheets can be inverted is expected in \cite[Remark~7.13]{Galashin}. Together with the motions, inversion generates a larger group of maps. Affolter and M\"uhlhoff study circle patterns under this group \cite{AM}. Doyle spirals are among their examples, and we have not compared these with our spiral sheets. A crease of a spiral sheet is the crease of the critical sheet times the number $E_L$ of its black facet, and these numbers are discrete exponential functions as in \cite{Kenyon}.

As far as we looked, we have not found Theorem~\ref{only}, the independence of the crease pattern in Theorem~\ref{closest}, the experiment of Section~\ref{bestsec}, Theorems~\ref{nameless} and~\ref{balanced}, the spiral sheets, or their four rules elsewhere. The same is true for the last sentence of Theorem~\ref{more}(c).

What about outlines that are far from critical ones? By Theorem~\ref{nameless}, a smooth sum over the facets that sees only the folded places, or only the open ones, and always ignores the crease pattern cannot single out a sheet. We do not know whether the strand numbers are the only sums with names that can, and what a rule can do that compares the open and the folded places of a facet. It is also open how round a sheet can be if its outline does not belong to a critical sheet, and what replaces the arcs in the experiment for such an outline.

\appendix
\section{Splines, and why the numbers \texorpdfstring{$m_S$}{m\_S} are positive}\label{splines}

Let $q_s(u)=\sin(u-s)^{k-1}$. For each $s$ this is a function in $V$. If $s$ lies between the knots $\theta_{i+k-1}$ and $\theta_{i+k}$, put $N_a(s)=\beta_{i,a}(q_s)$ for $i\le a<i+k$, and $N_a(s)=0$ for all other whole numbers $a$. So
\begin{equation}\label{marsden}
\sin(u-s)^{k-1}=\sum_aN_a(s)\,c_a(u) .
\end{equation}
The function $N_a$ is $0$ outside the interval from $\theta_a$ to $\theta_{a+k}$, and $N_{a+n}(s+\pi)=N_a(s)$. Up to a positive factor it is the trigonometric B-spline with the knots $\theta_a,\dots,\theta_{a+k}$ \cite{LycheWinther}. Let $\kappa_f$ be the numbers in $\sin(u)^{k-1}=\sum_f\kappa_fe^{ifu}$, where $f$ runs through the frequencies $-(k-1),-(k-3),\dots,k-1$. None of them is $0$.

\begin{lemma}[The matrix $M$ consists of moments]\label{moments}
For each of these frequencies,
\[
m_a(e^{ifu})=\frac1{\pi\kappa_f}\int N_a(s)\,e^{ifs}\,ds .
\]
\end{lemma}
\begin{proof}
Between the knots $\theta_{i+k-1}$ and $\theta_{i+k}$ we have $N_a(s)=\sum_g\kappa_g\,\beta_{i,a}(e^{igu})\,e^{-igs}$. In the integral, the term with $g=f$ gives $\kappa_f\,\omega_i\,\beta_{i,a}(e^{ifu})$, and the sum of these terms over $i$ is $\pi\kappa_fm_a(e^{ifu})$. It remains to show that the terms with $g\ne f$ add up to $0$. On each piece, such a term is a multiple of $\beta_{i,a}(e^{igu})$ times the difference of $e^{i(f-g)s}$ at the two ends. We collect the terms that belong to the same knot $x=\theta_{i+k}$. They are multiples of $j_x(e^{igu})\,e^{i(f-g)x}$, where $j_x=\beta_{i+1,a}-\beta_{i,a}$, and a $\beta_{i,a}$ with $a\notin I_i$ is $0$. The linear function $j_x$ is $0$ on $c_{i+1},\dots,c_{i+k-1}$. All these functions have the factor $\sin(u-\theta_{i+k})$, and there are $k-1$ of them, so they span the space of all functions in $V$ that vanish at $x$. So $j_x$ is a multiple of the evaluation at $x$, and $j_x(e^{igu})\,e^{i(f-g)x}=j_x(e^{ifu})$. For fixed $g$, the factor in front is the same at all knots. So we get a multiple of the sum of $j_x(e^{ifu})$ over all knots, and this is $0$, because the sum of all jumps from $0$ to $0$ is $0$.
\end{proof}

So up to constant factors of the rows, $M$ is the matrix of the numbers $\int N_a(s)e^{ifs}ds$ for the $k$ frequencies $f$. We can take more frequencies.

\begin{proposition}[Moments of splines are positive]\label{positive}
Let $k\le r\le n$, and let $r-k$ be even. Consider the $r\times n$ matrix with the entries $\int N_a(s)e^{ifs}ds$ for $f=-(r-1),-(r-3),\dots,r-1$. All its maximal minors are nonzero, and they have the same argument. So if we take $\cos(fs)$ and $\sin(fs)$ for the positive frequencies $f$ instead, and the constant $1$ if $0$ is one of the frequencies, then all maximal minors have the same sign.
\end{proposition}

This proves the two claims that we still need. For $r=k$ all $m_S$ have the same sign. In the proof of Theorem~\ref{best} we saw that $\sum_Sm_S\Delta_S(C_k)=\det(C_kM\T)=1$, and the minors of $C_k$ are positive. So the $m_S$ are positive. For $r=k+m$ we get a matrix $Z$ with positive maximal minors, after changing the sign of one row if necessary. Its rows contain those of $M$, because $m$ is even.

\begin{proof}
\emph{Knots.} We insert a new knot $x$, with $\theta_p\le x<\theta_{p+1}$, and also the knots $x+l\pi$ for all whole numbers $l$. This gives a new sequence $\theta'$ with $n+1$ knots in each period, and new functions $c'_b$. We allow equal knots, but at most $k-1$ of them. If the new knot is not among the $k-1$ knots of $c'_b$, then $c'_b$ is one of the old functions. Otherwise $c'_b$ and the old functions $c_{b-1}$ and $c_b$ share $k-2$ knots, and the remaining ones are $x$, $\theta_b$ and $\theta_{b+k-1}$, with $\theta_b\le x<\theta_{b+k-1}$. Also $\theta_{b+k-1}<\theta_b+\pi$, because each period still contains the $n\ge k$ different knots from the start. So
\begin{equation}\label{insert}
\sin(\theta_{b+k-1}-\theta_b)\;c'_b=\sin(\theta_{b+k-1}-x)\;c_{b-1}+\sin(x-\theta_b)\;c_b .
\end{equation}
No factor here is negative. Let $C$ and $C'$ be the matrices whose columns are the functions of one period, before and after. Then $C'=CB$ with a matrix $B$ that has $n$ rows and $n+1$ columns.

\emph{Minors of $B$.} In each period, only $k-1$ of the $n+1$ new functions have the new knot. So there are two neighbors $c'_{b-1}=c_{a-1}$ and $c'_b=c_a$ among the others, and we start the periods at $c'_b$ and at $c_a$. Then $B$ has two neighboring diagonals with entries that are not negative, and zeros elsewhere. So none of its minors is negative. Other choices of the periods move the first row or the first column to the end, and multiply it by $(-1)^{k-1}$, because $c_{a+n}=(-1)^{k-1}c_a$. This multiplies an $r\times r$ minor that contains it by $(-1)^{k-1}(-1)^{r-1}=1$. So for even $r-k$, no $r\times r$ minor of $B$ is negative, whatever the periods are. By the Cauchy--Binet formula, the same holds for products of such matrices.

\emph{Determinants of splines.} Now let $s_1<\dots<s_r<s_1+\pi$, none of them a knot, and insert each $s_l$ as a knot $k-1$ times. (For $k=1$ there is nothing to insert, since $N_a$ is $1$ between $\theta_a$ and $\theta_{a+1}$.) Then $\sin(u-s_l)^{k-1}$ is one of the new functions, and its column in the product of the matrices $B$ contains the coefficients in \eqref{marsden}. To see this, we go back through the steps, and consider for each function $c_b$ the interval from $\theta_b$ to $\theta_{b+k}$. Each step back replaces a function by one or two old ones, and their intervals contain the interval of this function. We start with an interval around $s_l$. So at the end, only functions $c_a$ with $\theta_a<s_l<\theta_{a+k}$ occur. These are independent, so the coefficients are those in \eqref{marsden}. Functions $c_a$ and $c_{a+ln}$ belong to the same row of the matrix, up to a sign. So for the labels $a$ in one period, let $N^\circ_a(s)=\sum_l(-1)^{(k-1)l}N_a(s+l\pi)$. We have shown that
\[
\det\bigl[N^\circ_{a_j}(s_l)\bigr]_{j,l=1,\dots,r}\ge0\qquad\text{for all }a_1<\dots<a_r\text{ in one period and }s_1<\dots<s_r<s_1+\pi .
\]

\emph{The integral.} All frequencies $f$ in the proposition have the parity of $k-1$. So $\int N_a(s)e^{ifs}ds$ is the integral of $N^\circ_a(s)e^{ifs}$ over one period. By Andr\'eief's formula, the minor of the moments with the columns $a_1,\dots,a_r$ is the integral of
\[
\det\bigl[N^\circ_{a_j}(s_l)\bigr]\;\det\bigl[e^{if_js_l}\bigr]
\]
over all $s_1<\dots<s_r$ in one period, where $f_1<\dots<f_r$ are the frequencies. The second determinant is Vandermonde's,
\[
\det\bigl[e^{if_js_l}\bigr]=\prod_{j<l}2i\sin(s_l-s_j)=(2i)^{r(r-1)/2}\cdot(\text{a positive number}) .
\]
So all these minors have the argument of $(2i)^{r(r-1)/2}$ or are $0$.

\emph{Not zero.} The first determinant is not $0$ for some $s_1,\dots,s_r$, and then also nearby, if the functions $N^\circ_{a_1},\dots,N^\circ_{a_r}$ are linearly independent. In fact all $N^\circ_a$ in one period are. For $s$ between $\theta_{i+k-1}$ and $\theta_{i+k}$, only those with $a\in I_i$ are not $0$, and they are $\beta_{i,a}(q_s)$, up to signs. The $\beta_{i,a}$ are independent, and the functions $q_s$ with $s$ in this interval span $V$, because no $\kappa_f$ is $0$. So in a linear combination that is $0$, the coefficients for $a\in I_i$ are $0$, for each $i$.
\end{proof}

\section{Sums over the facets}\label{sums}

This appendix contains the proofs for Section~\ref{othersec}. Here $A$, $B$, $C$ and $D$ are points of the plane.

\paragraph{When is a tiling a sheet?} Take a tiling with the corners and facets of a crease pattern, open and folded. Suppose that all facets are strictly convex and turn the right way: on the open sheet they all run counterclockwise, and on the folded sheet the white ones run counterclockwise and the black ones clockwise. Suppose also that at every inner corner the white angles add up to $\pi$, and the black ones, too, and that at every outer corner both sums are less than $\pi$. Then the tiling is a sheet, and it can be creased by every other crease pattern \cite[Definition~1.2 and Theorem~1.3]{Galashin}. The open sheet may overlap itself.

\paragraph{Square moves.} A square move replaces a corner $P=S+a+c$ by $P'=S+b+d$. The neighbors are $A=S+a+b$, $B=S+b+c$, $C=S+c+d$ and $D=S+d+a$. We use the same letters for the places of these corners. Before the move, the triangles $BCP$ and $DAP$ are white, and $ABP$ and $CDP$ are black, or they are parts of such facets. After the move, $ABP'$ and $CDP'$ are white, and $BCP'$ and $DAP'$ are black. By \eqref{product} there is a number $w$ between $0$ and $1$ with
\begin{equation}\label{six}
(P-t)(P'-t)=w\,(A-t)(C-t)+(1-w)\,(B-t)(D-t)\qquad\text{for all }t
\end{equation}
on the folded sheet. The same is true on the open sheet, by the same proof with $\overline\gamma$ in place of $\gamma$. Conversely, let six points satisfy \eqref{six}, and let the four triangles at $P$ turn the right way. Then this is a sheet with $n=4$ and $k=2$ and its square move. To see this, put $t=P$. Then $(A-P)(C-P)/((B-P)(D-P))$ is negative, so the white angles at $P$ add up to $\pi$, and the black ones, too. The place of $P'$ follows from \eqref{six}.

\paragraph{Exchange of colors.} Replace every corner by its complement in $\{1,\dots,n\}$. Then $k$ becomes $n-k$, the open sheet stays the same with the colors exchanged, and the folded sheet is reflected. So what we show for black facets and all $k$ with $3\le k\le n-3$ is also true for white ones, and the other way around.

\subsection*{Proof of Theorem~\ref{nameless}}

For $k=2$ and $k=n-2$ there is only one sheet with a given outline. So let $3\le k\le n-3$. We first treat the folded sheet. Below we compare the totals of two crease patterns, and get equations between a few values of $f_w$ and $f_b$. If some corner of the two patterns is a needle, we shift the folded sheet a little. So by continuity, each of these equations holds whenever its own polygons have their corners in $X$.

For a diagonal that cuts a polygon $Q$ into $Q_1$ and $Q_2$, let $\mathrm{cut}(Q)=f(Q)-f(Q_1)-f(Q_2)$, with $f=f_w$ if $Q$ is white and $f=f_b$ if $Q$ is black. We write the ends of the diagonal as an index. For a square move let
\begin{multline*}
\mu=f_w(BCP)+f_w(DAP)+f_b(ABP)+f_b(CDP)\\
-f_w(ABP')-f_w(CDP')-f_b(BCP')-f_b(DAP') .
\end{multline*}

\paragraph{Step 0: larger sheets.} \emph{Claim.} Take a sheet with $n$ labels and corners with $k$ labels, and put a new label $e$ between $n$ and $1$. We can glue a thin strip of triangles to the outline and get a sheet with $n+1$ labels, such that $e$ belongs to all old corners, or to none of them. The new corners depend only on the outline. This also works if the old sheet is a single white polygon ($k=1$, the corners are single labels) or a single black one ($k=n-1$).

\emph{In all sets.} Let $q_a=I_a+e$ for $1\le a\le n-k+1$. This is a chain of $n-k$ sides of the outline, from the outer corner that starts right after $e$ to the one that ends right before it. The new corners are $N_a=\{a,\dots,a+k\}$ for $1\le a\le n-k$. On the side from $q_a$ to $q_{a+1}$, glue the black triangle $q_aq_{a+1}N_a$ from outside, with the angle $\beta'_a$ at $q_a$ and $\beta_{a+1}$ at $q_{a+1}$. Between two of these triangles there is the white triangle $q_aN_{a-1}N_a$. For $1<a<n-k+1$ we need $\beta_a+\beta'_a=\pi-b_a$. Then the white triangle has the angle $\pi-w_a$ at $q_a$, because all angles there add up to $2\pi$. So choose $\beta'_1<\pi-b_1$, and then $\beta_2,\beta_3,\dots$ one after the other. This fixes $\beta'_a=\pi-b_a-\beta_a$. We choose $\beta_{a+1}$ small compared with $b_a+\beta_a$ and with $\pi-w_a$. Then $N_a$ is close to $q_a$. So the triangle has room, the white angles at $N_{a-1}$ add up to less than $\pi$, and so do the black ones at the last corner $q_{n-k+1}$. If the side from $q_a$ to $q_{a+1}$ belongs to a black facet, then this facet and the new triangle have the same set of labels, and together they are one facet. It is strictly convex, because its angle at $q_a$ is at most $b_a+\beta'_a<\pi$, and similarly at $q_{a+1}$. The new collection is weakly separated, because the new corners are intervals that do not contain $e$. It has $k(n-k)+1+(n-k)=(k+1)(n-k)+1$ corners, so it is a crease pattern. Hence the new tiling is a sheet.

\emph{In no set.} Exchange the colors, do the same, and exchange them again. Now the triangles glued to the sides are white. The chain has $k$ sides, from the outer corner that ends right before $e$ to the one that starts right after it.

The sides outside the chain stay outer sides. And two crease patterns of the old sheet give two crease patterns of the new one, with the same new corners.

\paragraph{Step 1: facets can be cut.} \emph{Claim.} We have $\mathrm{cut}(Q)=0$ for all diagonals of white polygons with at most $n-k+1$ corners and of black ones with at most $k+1$ corners, and $\mu=0$ for every square move.

In (a) and (b) the names of corners have three digits, and they mean sets for $n=6$ and $k=3$. There are further labels: $k-3$ of them, the set $S'$, belong to all corners that we name, and $n-k-3$ of them, the set $R'$, to none. We leave out $S'$ in the names.

\emph{(a) A cut depends only on the diagonal.} Start with any black quadrilateral $456$, $356$, $346$, $345$. This is a sheet with the labels $3,4,5,6$. Insert $2$ between $6$ and $3$, and then $1$ between $6$ and $2$, both in no set. This is a sheet with $n=6$ and $k=3$. Then insert $S'$ in all sets between $3$ and $4$, and $R'$ in no set between $6$ and $1$. The covered sides are those of the chain $456$, $156$, $126$, $123$, and sides of triangles that were glued there. So $123$, $234$, $345$, $456$ stay outer corners, and the facets at the sides between them do not change. Look at the crease patterns with the inner corners $136$, $236$, $346$ and either $146$ or $356$. They differ by the move from $146$ to $356$. It changes the white facets $16$, $36$, $46$, $56$ and the black facets $1346$, $1456$, $3456$, $1356$. None of them has the corner $234$, and only $3456$ has the corner $345$: before the move it is the triangle $345$, $346$, $456$, and afterwards it is the quadrilateral.

Now move the corner $345$ a little, in any direction. In the pattern with $146$, it belongs to the white triangle $234$, $345$, $346$ and to the black triangle $345$, $346$, $456$. So the black angle at $346$ changes. Correct this by moving $234$ on its ray from $236$. This changes the angle of the black triangle $234$, $236$, $346$ at $346$, but not at $236$. Then all sums at inner corners are right again: the white sum at $346$ follows, because the white sum minus the black sum is a multiple of $2\pi$ on the folded sheet, and the sum of all angles is $2\pi$ on the open one. The corner $234$ belongs to no other facets than these two triangles and the white triangle $123$, $234$, $236$. At the outer corners $123$, $234$, $345$ and $456$ there are only inequalities, and all other corners stay where they are. So we still have a sheet. Its two totals are equal, and only the terms with $3456$ depend on $345$. So for the quadrilateral $3456$ and the diagonal from $346$ to $456$, the cut does not change when $345$ moves. On the folded sheet, $345$ moves in all directions, too.

So for a black quadrilateral $pqrs$, $\mathrm{cut}_{pr}(pqrs)$ is locally constant in $s$. The places for $s$ form a convex region without some needles, which is connected. So this cut does not depend on $s$, and by a change of names it does not depend on $q$. For two different $q$ we can take the same $s$, close to the middle of the segment $pr$. So $\mathrm{cut}_{pr}(pqrs)=h_b(p,r)$ with a symmetric function $h_b$. For white quadrilaterals we get a function $h_w$ in the same way.

\emph{(b) These functions are zero.} Take any sheet with four labels and $k=2$, and call the labels $1$, $3$, $4$, $5$. Insert $6$ in all sets between $5$ and $1$, and then $2$ in no set between $1$ and $3$. This gives a crease pattern with $n=6$, $k=3$ and the inner corners $136$, $346$, $134$ and either $146$ or $356$. Then insert $S'$ in all sets between $5$ and $6$, and $R'$ in no set between $2$ and $3$. The covered sides, those of the chain $126$, $123$, $234$, $345$, belong to the facets $1236$, $1234$ and $34$. These do not take part in the following move. If we exchange $134$ for $236$, the facets are $1236$, $23$ and $34$, and they do not take part either. The move from $146$ to $356$ has $A=136$, $B=346$, $C=456$ and $D=156$. Count the facets that change. With $236$ in the pattern,
\[
\mu+\mathrm{cut}_{DA}(126,136,146,156)-\mathrm{cut}_{AB}(136,236,346,356)-\mathrm{cut}_{BC}(345,346,356,456)=0 ,
\]
and with $134$ in place of $236$,
\[
\mu+\mathrm{cut}_{DA}(126,136,146,156)+\mathrm{cut}_{AB}(134,136,146,346)-\mathrm{cut}_{BC}(345,346,356,456)=0 .
\]
The quadrilaterals with $126$ and $236$ are white, and those with $345$ and $134$ are black. The difference of the two equations is $h_w(A,B)+h_b(A,B)=0$. Any two points of $X$ can be $A$ and $B$, so $h_b=-h_w$. Put $h=h_w$. Then the first equation is
\begin{equation}\label{firstmove}
\mu+h(D,A)-h(A,B)+h(B,C)=0 .
\end{equation}
Now call the four labels $2$, $3$, $4$, $5$. Insert $6$ in all sets between $5$ and $2$, then $1$ in no set between $6$ and $2$, and $S'$ and $R'$ as before. The inner corners are $236$, $256$, $346$ and either $246$ or $356$. The covered sides, again those of the chain $126$, $123$, $234$, $345$, belong to the facets $1236$, $23$ and $34$, which do not take part in the move from $246$ to $356$. Here $A=236$, $B=346$, $C=456$, $D=256$, and
\begin{multline*}
\mu+\mathrm{cut}_{DA}(126,236,246,256)+\mathrm{cut}_{AB}(234,236,246,346)\\
-\mathrm{cut}_{CD}(156,256,356,456)-\mathrm{cut}_{BC}(345,346,356,456)=0 ,
\end{multline*}
where the first and the third quadrilateral are white. So
\[
\mu+h(D,A)-h(A,B)-h(C,D)+h(B,C)=0 .
\]
This and \eqref{firstmove} hold for the same six points. The difference is $h(C,D)=0$, for any two points. So $h=0$ and $\mu=0$.

\emph{(c) Larger facets.} Take a strictly convex white polygon with $m$ corners, $5\le m\le n-k+1$, and call them $2,3,\dots,m+1$. Insert $1$ in all sets, before $2$. The corners are now $12,13,\dots,1(m+1)$ and $23,34,\dots,m(m+1)$. Then insert $k-2$ labels, the set $S'$, in all sets between $2$ and $3$, and after them $n-k+1-m$ labels in no set between $4$ and $5$. Look at the move from $13$ to $24$. It changes the white facets $1,2,3,4$ and the black facets $123,134,124,234$, always with $S'$. The two insertions do not add corners to these facets. In the first one, the sides that we cover are $34$, $45$, \dots, $1(m+1)$, $12$. They belong to white facets before and after the move, and the triangles glued to them are black. In the second one, the glued triangles are white, and the white facets at the covered sides do not contain all of $S'$. So the change of the total is
\[
f_w(Q)-f_w(Q\text{ without }13)-f_w(12,13,14)+\mu-\mathrm{cut}_{14,34}(14,24,34,45)=0 ,
\]
where $Q$ is the polygon. Since $\mu=0$ and cuts of quadrilaterals are $0$, we can cut off a corner. By induction, all cuts of $Q$ are $0$: cut off a corner that is not an end of the diagonal, and use the claim for fewer corners. For black facets, exchange the colors.

\paragraph{Step 2: angles.} Let $f$ be $f_w$ or $f_b$. For a point $s$ inside a triangle $pqr$, let $\mathrm{in}_s(pqr)=f(pqs)+f(qrs)+f(rps)-f(pqr)$.

\emph{This depends only on $s$.} Let $pqrt$ be a strictly convex quadrilateral, and let $s$ be a point inside $pqr$ and inside $pqt$. Then $qrts$ and $rtps$ are strictly convex, too. By step~1, each of the three quadrilaterals can be cut in two ways with the same result. Together these three equations say $\mathrm{in}_s(pqr)=\mathrm{in}_s(pqt)$. Now let $pqr$ and $pqt$ be any two triangles around $s$. For large $T$, the point $e=s+T(s-q)+(s-p)$ lies so far away that $pqre$ and $pqte$ are strictly convex, and $s$ lies inside $pqe$. So $\mathrm{in}_s(pqr)=\mathrm{in}_s(pqe)=\mathrm{in}_s(pqt)$. Hence $\mathrm{in}_s$ does not change if one corner moves, and the set of all triangles around $s$ is open and connected. So $\mathrm{in}_s(pqr)=j(s)$ with a smooth function $j$ on $X$.

\emph{Without angles.} The sum of $j(q)\angle_q/2\pi$ over the corners $q$ of a polygon can be cut like $f$, and for this sum $\mathrm{in}_s$ is $j(s)$, too. Let $f'$ be $f$ minus this sum. Then $\mathrm{in}_s=0$ for $f'$. Let $F(p,q,r)$ be $f'(pqr)$ if $p,q,r$ run counterclockwise, and $-f'(pqr)$ if they run clockwise. For any four points in general position
\[
F(p,q,r)=F(o,p,q)+F(o,q,r)+F(o,r,p) ,
\]
because this is a cut or the equation $\mathrm{in}_s=0$. If $p,q,r$ come to lie on a line, take a point $o$ that is not on it. So $F$ is a smooth function of any three different points of $X$, and with a base point $o$ it is the sum of $g(S,T)=F(o,S,T)$ over the three sides, where $g(S,T)=0$ if one of the two points is $o$. The point $o$ is like one more needle for $g$.

Let $F_w,F_b,j_w,j_b$ belong to $f_w$ and $f_b$, and let $H=F_w+F_b$ and $\kappa=(j_w+j_b)/2$. On the folded sheet, white triangles run counterclockwise and black ones clockwise. The sum of $F_b$ over $(A,B,P)$, $(B,C,P)$, $(C,D,P)$, $(D,A,P)$ does not depend on $P$. So $-F_b(A,B,P)-F_b(C,D,P)$ is $F_b(B,C,P)+F_b(D,A,P)$, up to a number that does not depend on $P$. The same is true for $P'$. The angles at $A,B,C,D$ do not change in the move, and at $P$ the white and the black angles each add up to $\pi$. So $\mu=0$ becomes
\begin{equation}\label{balance}
H(B,C,P)+H(D,A,P)+\kappa(P)=H(A,B,P')+H(C,D,P')+\kappa(P') .
\end{equation}

\paragraph{Step 3: moves next to a corner.} \emph{Claim.} The function $\kappa$ is constant, and $H(p,q,r)$ is a constant times the area of the triangle $pqr$, with its sign.

Let $A$ and $C$ be different points, $c=C-A$, and let $z$ and $z'$ be two complex numbers. For small $\varepsilon>0$ put $P=A+\varepsilon z$ and $P'=C+\varepsilon z'$. Then \eqref{six} holds with $w=1-\varepsilon$ exactly if $B-A$ and $D-A$ are the two roots $x$ of
\begin{equation}\label{roots}
x^2-(z+z'+c)\,x+z(c+\varepsilon z')=0 .
\end{equation}
For $\varepsilon=0$ this says $z=(B-A)(D-A)/c$ and $z'=-(B-C)(D-C)/c$. With these formulas one checks the eight triangles: for small $\varepsilon$ they turn the right way exactly if $B$ and $D$ both lie on the right of the line from $A$ to $C$. If both lie on its left, everything is right after we exchange $P$ and $P'$, so that $P$ is close to $C$ and $P'$ is close to $A$.

With $H(p,q,r)=g(p,q)+g(q,r)+g(r,p)$, where $g(S,T)=H(o,S,T)$, equation \eqref{balance} is
\begin{multline}\label{expand}
g(A,P)+g(C,P')=\kappa(P')-\kappa(P)+g(A,B)+g(C,B)+g(C,D)+g(A,D)\\
-g(P,B)-g(P,D)-g(P',B)-g(P',D)-g(C,P)-g(A,P') .
\end{multline}

\emph{(i) $\kappa$ is constant.} Let $\varepsilon$ go to $0$. If $B$ and $D$ lie on the right, the right side of \eqref{expand} goes to $\kappa(C)-\kappa(A)$. So $g(A,A+\varepsilon z)+g(C,C+\varepsilon z')$ has this limit. If they lie on the left, we get $\kappa(A)-\kappa(C)$ for the same sum. With $x=(B-A)/c$ and $y=(D-A)/c$ we have $z=cxy$ and $z'=-c(x-1)(y-1)$. On the right, $x$ and $y$ run through the lower half plane, and on the left through the upper one. In both cases the pairs $(z,z')$ form an open connected set, $z$ runs through all numbers that are not in $[0,\infty)c$, and $z'$ through all that are not in $(-\infty,0]c$. So for two such $z$, the difference of the $g(A,A+\varepsilon z)$ goes to $0$, and the same is true for $z'$. Hence both limits are equal, and $\kappa(A)=\kappa(C)$. Now $g(A,A+\varepsilon z)+g(C,C+\varepsilon z')$ goes to $0$. Use this for three points in place of two. It follows that $g(A,A+\varepsilon z)$ goes to $0$ for each $A$ and $z$.

\emph{(ii) First order.} If $B\ne D$, the roots of \eqref{roots} are smooth functions of $z$, $z'$ and $\varepsilon$, also at $\varepsilon=0$. So the right side of \eqref{expand} is smooth there, and it is $0$ for $\varepsilon=0$. Compare $z$ and $rz$ for $0<r<1$ close to $1$, with the same $z'$: we get $g(A,A+\varepsilon z)-g(A,A+r\varepsilon z)=\varepsilon N(\varepsilon,z)$ with a smooth $N$. Put $r^j\varepsilon$ in place of $\varepsilon$ and add up for $j=0,1,2,\dots$ This gives $g(A,A+\varepsilon z)=\varepsilon M(\varepsilon,z)$, and $M=\sum_jr^jN(r^j\varepsilon,z)$ is smooth up to $\varepsilon=0$. It also depends smoothly on $A$. Let $\Lambda_A(z)=M(0,z)$. This is smooth for $z\ne0$, and $\Lambda_A(rz)=r\Lambda_A(z)$ for $r>0$. Let $p_S(T)$ be the derivative of $g(S,T)$ by $S$, a real linear form. It stays bounded if $T$ goes to $S$. The first order of \eqref{expand} is
\begin{equation}\label{firstorder}
\Lambda_A(z)+\Lambda_C(z')=\bigl[p_A(C)-p_A(B)-p_A(D)\bigr]z+\bigl[p_C(A)-p_C(B)-p_C(D)\bigr]z'
\end{equation}
for all $B$ and $D$ on the same side of the line $AC$.

\emph{(iii) $g$ is an integral.} Let $D$ go to $A$ in \eqref{firstorder}. Then $z$ goes to $0$ and $z'$ to $B-C$, and we get $\Lambda_C(B-C)=-p_C(B)(B-C)$. So if $S$ moves towards $T$ on the segment $ST$, then $g(S,T)$ changes at the rate $-\Lambda_S(T-S)$, and it goes to $0$ at the end. Hence $g(S,T)$ is the integral of $\Lambda$ over the segment, as long as there are no needles on it. Since $g(T,S)=-g(S,T)$, all $\Lambda_A$ are odd.

\emph{(iv) $\Lambda_A$ is linear.} Fix $A,B,C$, and let $D$ move. Let $\beta=(B-A)/(C-A)$. Then $z=\beta(D-A)$ and $z'=(1-\beta)(D-C)$. Let
\[
T_A(D;\beta)=\Lambda_A(\beta(D-A))+p_A(D)(\beta(D-A)) .
\]
In \eqref{firstorder} the other terms are affine functions of $D$. So $T_A(D;\beta)+T_C(D;1-\beta)$ is an affine function of $D$, on the side of the line $AC$ where $B$ is. For real $\beta$, both terms are $0$ by (iii). Take the derivative by the imaginary part of $\beta$ at a real $\beta$ between $0$ and $1$. It says that $S_A(D)-S_C(D)$ is affine, where
\[
S_A(D)=p_A(D)(i(D-A))+\Lambda'_A(D-A) ,
\]
and $\Lambda'_A(u)$ is the derivative of $\Lambda_A$ at $u$ in the direction $iu$. This holds on both sides of the line $AC$, with the same affine function, because $S_A$ and $S_C$ are smooth across the line. Also $T_A(D;\beta)=Q_A(D-A;\beta)+\mathrm{Im}(\beta)\,S_A(D)$ with
\[
Q_A(u;\beta)=\Lambda_A(\beta u)-\mathrm{Re}(\beta)\Lambda_A(u)-\mathrm{Im}(\beta)\Lambda'_A(u) .
\]
So $Q_A(D-A;\beta)+Q_C(D-C;1-\beta)$ is an affine function of $D$ on this side. Each of the two terms is linear along the rays from its point. So the second derivative of the first one vanishes on the vector $D-A$, that of the second one on $D-C$, and these second derivatives are opposite. So they vanish, and $Q_A(u;\beta)$ is linear in $u$ on a half plane. With other points $C$ we get all half planes, so $Q_A(u;\beta)$ is linear for all $u\ne0$. Now let $\beta=1+i\tau$, and take the part of order $\tau^2$. Write $\Lambda_A(u)=\abs u\,\psi(\arg u)$. Then $\abs u(\psi''+\psi)$ is linear in $u$, so $\psi''+\psi$ is a combination of the cosine and the sine of the angle. But the first Fourier coefficients of $\psi''+\psi$ are $0$. So $\psi''+\psi=0$, and $\Lambda_A$ is linear. Hence $\Lambda$ is a smooth $1$-form on $X$ without $o$.

\emph{(v) The area.} Let $\varrho$ be the density of the $2$-form $d\Lambda$. If $A$ moves by a small multiple of $i(D-A)$, then the segment $AD$ sweeps a thin triangle on its left. By Stokes, $S_A(D)=-\Psi_A(D)$ with
\[
\Psi_A(D)=\abs{D-A}^2\int_0^1\varrho(A+t(D-A))\,(1-t)\,dt .
\]
Along the ray from $A$, the second derivative of $\Psi_A$ at $D$ is $\varrho(D)$. By (iv), $\Psi_A-\Psi_C$ is affine, so the matrix of second derivatives at $D$ is the same for all $A$. Its value on every unit vector is $\varrho(D)$, so it is $\varrho(D)$ times the unit matrix. Then the third derivatives show that both partial derivatives of $\varrho$ are $0$, and $\varrho$ is constant. So $H(p,q,r)$ is this constant times the signed area, for every triangle without needles (and without $o$, which we can choose elsewhere). If a triangle $ABC$ has needles inside, let $N$ be one of them, and take a point $S$ inside, slightly behind $N$ on the line from $A$. Then $N$ lies on the side $AS$, and the three triangles $SAB$, $SBC$, $SCA$ have fewer needles inside. $H(A,B,C)$ is the sum of its values on them. A triangle with needles only on its sides is a limit of triangles without needles. So the formula holds for all triangles, and this proves the claim.

\paragraph{Step 4: the sum.} By step~1 we can cut all facets into triangles. By step~3, $F_w=\eta\cdot\text{area}-F_b$ with a constant $\eta$. Go around every facet in the order that is counterclockwise on the open sheet. On the folded sheet, this is counterclockwise for white facets and clockwise for black ones. So a white facet gives $\eta$ times its area minus the sum of $g(S,T)=F_b(o,S,T)$ over its sides, and a black one gives minus the same sum over its own sides. Every crease is passed twice, in opposite directions, and cancels. Only the outer sides are left. The angles at an inner corner give $(j_w+j_b)/2=\kappa$, and there are $(k-1)(n-k-1)$ inner corners. So the total is
\[
\eta\,U+\kappa\,(k-1)(n-k-1)-\sum_ag(I_a,I_{a+1})+\sum_a\frac{j_w(I_a)\,w_a+j_b(I_a)\,b_a}{2\pi} ,
\]
where the $I_a$ stand for the places of the outer corners, and $U$ is the area of the white facets. The outlines give $U$, as we said after the theorem, and everything else in the formula depends only on them, too. The same computation shows that all rules in (b) ignore the pattern.

\paragraph{The open sheet.} Steps 0 and 1 are the same, with the open places. In step~2 all triangles run counterclockwise, and \eqref{balance} holds for $H=F_w-F_b$. In step~3 the eight triangles are right exactly if $B$ lies on the right of the line from $A$ to $C$ and $D$ on the left, and then we can also exchange $P$ and $P'$. So in (i) the same pair $(z,z')$ gives both limits, $\kappa(C)-\kappa(A)$ and $\kappa(A)-\kappa(C)$, and $\kappa$ is constant. The rest is the same, with $D$ on the other side of $AC$ than $B$. In step~4 we have $F_w=\eta\cdot\text{area}+F_b$, and the sum over the outer sides has the sign $+$.\qed

\subsection*{Proof of Theorem~\ref{named}}

(a) If we cut a white facet from $K+a$ to $K+b$, the length of the cut counts once with $\nu_b-\nu_a$ and once with $\nu_a-\nu_b$. So we can cut white facets, and it is enough to compare the triangles of a square move. Put $t=A,B,C,D,P$ in \eqref{six}. This gives
\begin{align*}
\abs{PA}\abs{P'A}&=(1-w)\abs{AB}\abs{DA},&\abs{PB}\abs{P'B}&=w\abs{AB}\abs{BC},\\
\abs{PC}\abs{P'C}&=(1-w)\abs{BC}\abs{CD},&\abs{PD}\abs{P'D}&=w\abs{DA}\abs{CD},
\end{align*}
and $w\abs{PA}\abs{PC}=(1-w)\abs{PB}\abs{PD}$. Before the move, $\nu_a$ has the factor $\log\abs{CP}-\log\abs{BP}$ in the total, and after the move it has $\log\abs{P'A}+\log\abs{CD}-\log\abs{AB}-\log\abs{DP'}$. These are equal, because
\[
\frac{\abs{CP}}{\abs{BP}}=\frac{(1-w)\abs{PD}}{w\abs{PA}}=\frac{\abs{P'A}\abs{CD}}{\abs{AB}\abs{DP'}} .
\]
For $\nu_b$ the factors are $\log\abs{BP}+\log\abs{DA}-\log\abs{BC}-\log\abs{AP}$ and $\log\abs{DP'}-\log\abs{P'C}$. They are equal, because
\[
\frac{\abs{DP'}}{\abs{P'C}}=\frac{w\abs{DA}\abs{PC}}{(1-w)\abs{BC}\abs{PD}}=\frac{\abs{DA}\abs{BP}}{\abs{BC}\abs{AP}} .
\]
For $\nu_c$ and $\nu_d$, exchange $A$ with $C$ and $B$ with $D$. So the total is the same for all crease patterns, because square moves connect them. If all $\nu_i$ are equal, every facet counts $0$, so the strand numbers add up to $0$.

(b) Start the cyclic order of the labels with $j$. In every facet, take the side between the corners with the last and the first label. Let $M_j$ be the set of these sides. A crease between $K+a$ and $K+b$ is a step between neighboring labels in both of its facets, and it belongs to $M_j$ if the place just before $j$ lies in this step. This is the same condition for both facets. So $M_j$ is a matching. Its boundary is $\{j-k,\dots,j-1\}=I_{j-k}$, and it is the only matching with this boundary \cite[Proposition~5.13]{MS}. If we go from $M_j$ to $M_{j+1}$, only the facets with the label $j$ change their side: from the side that arrives at the corner with the label $j$ to the side that leaves it. So $\sigma_j$ is the sum of the logarithms of the lengths over $M_j$ minus the same sum over $M_{j+1}$, up to the outer sides of black facets, which belong to the outline.

By the proof of Lemma~\ref{all}(c), the crease between $K$ and $L$ has the length $\kappa\abs{F_K}\abs{\tilde F_L}$, where the numbers $\kappa>0$ are those of the lemma, not the function $\kappa$ of the last proof. They belong to the matrix of the sheet and not to $\lambda$ and $\lt$. At an outer side, $\abs{\lambda_a}$ or $2\abs{\lt_a}$ takes the place of the missing number. Every facet has exactly one side in $M_j$. So the product of the lengths over $M_j$ consists of the product of all $\abs{F_K}$ and $\abs{\tilde F_L}$, which does not depend on $j$, the product of the $\kappa$ over $M_j$, and numbers that are given by the outline. By Postnikov's theorem, which we used in the proof of Theorem~\ref{best}, the product of the $\kappa$ over $M_j$ is $\Delta_{I_{j-k}}$, up to a factor that is the same for all $j$. So between two sheets with the same $\lambda$ and $\lt$, $\sigma_j$ changes by as much as $\log\Delta_{I_{j-k}}-\log\Delta_{I_{j-k+1}}$. This gives (b).

(c) Suppose that the total is the same for all sheets with the same outline, for every outline. Then every critical sheet is a stationary point. By Theorem~\ref{balanced}(a), for all choices of the angles there is a real polynomial $q$ of degree at most $2$ in two variables, such that $\nu_i$ is its value at the point $v_i$ of the circle. Move only $\theta_1$. The other $n-1\ge5$ points determine $q$ on the circle, because a polynomial of degree $2$ that is not $0$ on the circle has at most four zeros there. So $q$ does not change, and it has the value $\nu_1$ on an arc. Hence $q$ is constant on the circle, and all $\nu_i$ are equal.\qed

\subsection*{Proof of Theorems~\ref{balanced} and~\ref{more}}

We start with the spiral sheets. Then we prove Theorem~\ref{balanced}(a) and Theorem~\ref{more}(b) together: for the critical sheet, put $\beta=0$.

\paragraph{Spirals are sheets.} Let $w_j=1/(1-\beta v_j)$. So $E_S$ is the product of the $w_j$ with $j\in S$. Let $e_S$ be the product of the $v_j$ with $j\in S$. For the corners of a white facet $K$ and of a black facet $L$, \eqref{spiral} says
\begin{align*}
x_{K+a}&=\tfrac1\beta(E_Kw_a-1),&y_{K+a}&=\tfrac1\beta\,e_KE_K(w_a-1),\\
x_{L-a}&=\tfrac1\beta(E_L-1)-E_Lv_a,&y_{L-a}&=e_LE_L(\overline{v_a}-\beta) .
\end{align*}
Since $\abs\beta<1$, the map $\zeta\mapsto1/(1-\beta\zeta)$ takes the unit circle to a circle of radius $\abs\beta/(1-\abs\beta^2)$ and keeps the orientation. So the points $w_a$ run counterclockwise around this circle, as the $v_a$ do on the unit circle. This gives the radii in Theorem~\ref{more}(a). It also shows that all facets are strictly convex, that their corners run counterclockwise on the open sheet, and that folding turns the white facets and turns the black ones over.

The angle of such a facet at a corner is half of the arc on its circle that runs counterclockwise from the next corner to the one before. Go counterclockwise around a corner $S$. The white facets $S-a$ give arcs between points $w_x$ with $x\notin S$, and each of these arcs starts where the one before has ended. The black facets $S+x$ give arcs between points $v_a$ with $a\in S$ in the same way. How often such arcs go around their circle depends only on the order of the labels. For the critical sheet, both sums of angles are $\pi$ at an inner corner and less than $\pi$ at an outer one. So the same is true here, and for each crease pattern the tiling is a sheet.

It is the same sheet for all crease patterns. To see this, we compare it with the critical sheet. On the open sheet, the crease from $K+a$ to $K+b$ is $E_L(v_b-v_a)$ with $L=K+a+b$, and for the critical sheet it is $v_b-v_a$. So its length has got the factor $\abs{E_L}$, which belongs to a black facet. The numbers $\kappa$ in the proof of Lemma~\ref{all}(c) are the lengths of the sides, up to factors that belong to facets and to labels. By Postnikov's theorem, which we used in the proof of Theorem~\ref{best}, they determine the matrix $C$ up to positive factors of its columns. So the spiral sheet has the same matrix $C$ as the critical one. For the outline, let $\varepsilon_i=E_{\{i,\dots,i+k\}}$. The side from $I_i$ to $I_{i+1}$ is $\varepsilon_i(v_{i+k}-v_i)$ on the open sheet, and $v_{i+1}\cdots v_{i+k-1}$ times this on the folded one. So up to positive factors, $\lambda_i$ is the same as for the critical sheet, and $\lt_i$ has got the factor $\varepsilon_i$. Nothing here depends on the crease pattern.

\paragraph{The rules of critical and of spiral sheets.} \emph{Columns as polynomials.} Let $v_{j+n}=v_j$ and $\nu_{j+n}=\nu_j$. With $\zeta=e^{2iu}$ and up to a factor, the column $c_i$ in \eqref{columns} is the polynomial $p_i(\zeta)=\prod_{j=1}^{k-1}(\zeta-v_{i+j})$. The factor does not matter: if we multiply a column by a number and change $\lambda$ and $\lt$ accordingly, every $\Delta_{I_a}$ only gets a constant factor. So columns are polynomials of degree at most $k-1$. In this language, the real and the imaginary part of $\lambda_i$ span the same space as the constant term and the highest coefficient of $p_i$. And the relations $\sum_i\lt_ic_i=0$ are the two equations
\begin{equation}\label{edges}
\sum_i(v_{i+k}-v_i)\,\varepsilon_i\,p_i=0\qquad\text{and}\qquad\sum_i\frac{v_{i+k}-v_i}{v_iv_{i+1}\cdots v_{i+k}}\,\overline{\varepsilon_i}\,p_i=0 ,
\end{equation}
where $\varepsilon_i=1$ if $\beta=0$. Both are telescoping sums. To see this, let $q_i=\prod_{j=0}^{k-1}(\zeta-v_{i+j})$. Then $1-\beta\zeta$ times the terms of the first sum are $h_i-h_{i+1}$ with $h_i=q_i/\prod_{j=0}^{k-1}(1-\beta v_{i+j})$. And $\zeta-\overline\beta$ times the terms of the second sum are $h_i-h_{i+1}$ with $h_i=q_i/\prod_{j=0}^{k-1}(v_{i+j}-\overline\beta)$.

Change the sheet in first order, with the same outline. Then column $i$ changes by a polynomial $d_i$. We can choose the basis of the rows such that $d_i$ has no constant term and no term of degree $k-1$. The $d_i$ satisfy \eqref{edges} in place of the $p_i$. The derivative of $\log\Delta_{I_a}$ is the sum of $\xi_{a,i}(d_i)$ over $i\in I_a$, where $\xi_{a,i}(z)$ is the coefficient of $p_i$ if we write the polynomial $z$ as a combination of the $p_j$ with $j\in I_a$.

\emph{These coefficients.} Let $z$ be a polynomial of degree at most $k-1$, and for $0\le m\le k$ let $r_m$ be the product of $v_{i+m}-v_{i+l}$ over all $l\ne m$ between $0$ and $k$. The sum of $z(v_{i+m})/r_m$ over all $m$ is the divided difference of $z$ at $k+1$ points, so it is $0$. Hence the part of the sum with $i+m\ge a+k$ is minus the part with $i+m\le a+k-1$. For $z=p_j$ with $j\in I_a$, the first part is $0$ if $j>i$, and the second one is $0$ if $j<i$, because $p_j$ vanishes at $v_{j+1},\dots,v_{j+k-1}$. For $z=p_i$ the first part is $1/(v_{i+k}-v_i)$. So $\xi_{a,i}(z)$ is $v_{i+k}-v_i$ times the sum of $z(v_{i+m})/r_m$ over all $m$ with $i+m\ge a+k$.

\emph{The sum.} By Theorem~\ref{named}(b), the derivative of the total is the sum of the derivatives of $\log\Delta_{I_a}$ with the factors $\nu_{a+k}-\nu_{a+k-1}$. So it is $\sum_iT_i(d_i)$, where $T_i$ is the sum of $(\nu_{a+k}-\nu_{a+k-1})\,\xi_{a,i}$ over $a=i-k+1,\dots,i$. In $T_i(z)$, the number $z(v_{i+m})/r_m$ gets the factor $\nu_{i+m}-\nu_i$. Since the sum of all $z(v_{i+m})/r_m$ is $0$, this gives
\begin{equation}\label{divided}
T_i(z)=(v_{i+k}-v_i)\cdot(\text{the divided difference of $\nu z$ at $v_i,\dots,v_{i+k}$}) ,
\end{equation}
where $\nu z$ has the value $\nu_jz(v_j)$ at $v_j$.

\emph{The four rules.} The divided difference at $v_i,\dots,v_{i+k}$ is $0$ for the functions $1,\zeta,\dots,\zeta^{k-1}$. It is $\varepsilon_i$ for $\zeta^k/(1-\beta\zeta)$, and $(-1)^k\,\overline{\varepsilon_i}/(v_i\cdots v_{i+k})$ for $1/(\zeta-\overline\beta)$. Let $\Phi$ be the space spanned by these $k+2$ functions. It consists of all $G/\bigl((1-\beta\zeta)(\zeta-\overline\beta)\bigr)$, where $G$ is a polynomial of degree at most $k+1$. Now let $\nu=G_0/Q$, where $Q=\zeta(1-\beta\zeta)(\zeta-\overline\beta)$ and $G_0$ is a polynomial of degree at most $4$. If $z$ has only terms of degree $1,\dots,k-2$, like the $d_i$, then $\nu z$ belongs to $\Phi$. So by \eqref{divided}
\begin{equation}\label{shape}
T_i(z)=(v_{i+k}-v_i)\Bigl(\chi(z)\,\varepsilon_i+\chi'(z)\,\frac{\overline{\varepsilon_i}}{v_i\cdots v_{i+k}}\Bigr)
\end{equation}
with linear functions $\chi$ and $\chi'$ that do not depend on $i$. By \eqref{edges} for the $d_i$, $\sum_iT_i(d_i)=0$. The functions $G_0/Q$ form a space of dimension $5$. It contains $1$, $\zeta$, $\zeta^2/(1-\beta\zeta)$, and on the circle also the conjugates of the last two. These five are independent. So the functions $G_0/Q$ that are real on the circle are those in the two theorems.

\emph{There are no others.} Suppose that the sheet is stationary, and let first $n\ge2k$. The $d_i$ are arbitrary, apart from the conditions above. So there are linear functions $\chi$ and $\chi'$ such that \eqref{shape} holds for all $i$ and all $z$ with terms of degree $1,\dots,k-2$. By \eqref{divided} this says: if we subtract a suitable combination of $\zeta^k/(1-\beta\zeta)$ and $1/(\zeta-\overline\beta)$ from $\nu z$, then the divided difference at any $k+1$ neighboring points is $0$. So on any $k+1$ neighboring points, this is a polynomial of degree at most $k-1$. Neighboring groups share $k$ points, so it is the same polynomial for all of them. Hence on all $n$ points $\nu z$ is equal to a function in $\Phi$. For $z=\zeta$ and for $z=\zeta^{k-2}$ we see that $\nu Q$ and $\zeta^{k-3}\nu Q$ are on the $n$ points equal to polynomials $G_1$ and $G_2$ of degree at most $k+1$. The polynomial $\zeta^{k-3}G_1-G_2$ has at most the degree $2k-2$ and $n>2k-2$ zeros, so it is $0$. Hence the degree of $G_1$ is at most $4$, and $\nu=G_1/Q$ on the $n$ points. Since $\nu$ is real there and $n>4$, $G_1/Q$ is real on the whole circle.

For $n<2k$, exchange the colors. A crease is the same step from $a$ to $b$ for its white and for its black facet. So the totals over the white and over the black facets differ only by the outer sides, and the exchanged sheet has the same totals with the same $\nu_i$, up to a function of the outline. Put $v'_i=(\overline\beta-v_i)/(1-\beta v_i)$. These points run counterclockwise around the unit circle, too, and
\[
\frac1{1-\beta v'_i}=\frac{1-\beta v_i}{1-\abs\beta^2}\qquad\text{and}\qquad\frac{v'_i}{1-\beta v'_i}=\frac{\overline\beta-v_i}{1-\abs\beta^2}=-\frac{v_i\,\overline{(1-\beta v_i)}}{1-\abs\beta^2} .
\]
So up to a motion and a change of scale, the exchanged sheet is the spiral sheet with the points $v'_i$ and the same $\beta$. The functions $G_0/Q$ are those that have at most simple poles at $0$, $\overline\beta$, $1/\beta$ and $\infty$, or for $\beta=0$ at most double poles at $0$ and $\infty$. The map $\zeta\mapsto(\overline\beta-\zeta)/(1-\beta\zeta)$ permutes these points. So the functions for $v'_i$ are the same as those for $v_i$.

\paragraph{Equal gaps.} For Theorem~\ref{balanced}(b), let all gaps be equal, and shift all labels by one. The outline of the critical sheet goes to itself, up to a motion, because $\lambda_{i+1}$ and $\lt_{i+1}$ arise from $\lambda_i$ and $\lt_i$ by a turn. So the shift maps the sheets with this outline to each other. It keeps the critical sheet, and it takes the change of $\sigma_i$ from its value at the critical sheet to that of $\sigma_{i+1}$. Suppose that $\sum_i\nu_i\sigma_i$ has a strict local minimum at the critical sheet. Then so have all $n$ shifted totals, and so has their sum. But up to a constant, this sum is $(\nu_1+\dots+\nu_n)(\sigma_1+\dots+\sigma_n)$, and $\sigma_1+\dots+\sigma_n=0$. This is a contradiction, because there are other sheets with this outline as close as we like.

\paragraph{Inverted sheets.} Take a crease pattern as in Theorem~\ref{more}(c), and write its corners as matrices
\[
M_S=\begin{pmatrix}x_S&y_S\\\overline{y_S}&\overline{x_S}\end{pmatrix}\qquad\text{with}\qquad D_S=\det M_S=\abs{x_S}^2-\abs{y_S}^2>0 .
\]
After a half turn of the folded sheet, the places \eqref{inverted} belong to $M_S^{-1}$ in the same way. Let $S$ and $T$ be the two ends of a side of length $s$. The side is as long on the folded sheet as on the open one. So there are numbers $m$ and $l$ of absolute value $1$ such that it is $sm\overline l$ on the open sheet and $sml$ on the folded one, or
\[
M_T-M_S=s\begin{pmatrix}m\\\overline m\end{pmatrix}\begin{pmatrix}\overline l&l\end{pmatrix} .
\]
Folding turns a white facet by $l^2$, and it takes a step $z$ in a black facet to $m^2\overline z$. So if we choose the signs and the order of $S$ and $T$ well, $l$ is the same for all sides of a white facet, and $m$ is the same for all sides of a black one.

\emph{The new sides.} Let $M^*$ be the matrix with $M^*M=MM^*=\det M$. For $2\times2$ matrices, $M^*$ depends linearly on $M$. If $M$ is a column times a row, then $M^*$ times this column is $0$, and so is this row times $M^*$. So
\begin{equation}\label{pq}
\begin{pmatrix}p\\\overline p\end{pmatrix}=M_S^*\begin{pmatrix}m\\\overline m\end{pmatrix}\qquad\text{and}\qquad\begin{pmatrix}\overline q&q\end{pmatrix}=\begin{pmatrix}\overline l&l\end{pmatrix}M_S^*
\end{equation}
do not change if we put $T$ in place of $S$. Hence $q$ belongs to the white facet, like $l$, and $p$ to the black one, like $m$. We get
\[
M_T^{-1}-M_S^{-1}=-M_T^{-1}(M_T-M_S)M_S^{-1}=-\frac s{D_SD_T}\begin{pmatrix}p\\\overline p\end{pmatrix}\begin{pmatrix}\overline q&q\end{pmatrix} .
\]
So the new sides have the same form as the old ones, with $p$ and $q$ in place of $m$ and $l$, up to positive factors and a common sign. In particular, folding turns the new white facets, and it turns the new black ones over. The new length is
\begin{equation}\label{newlength}
\frac{\abs p\,\abs q}{D_SD_T}\,s .
\end{equation}

\emph{The new facets.} On a white facet we have $y=l^2x+c$ with a constant $c$. So $\abs x^2-\abs y^2=-\abs c^2-2\,\mathrm{Re}(\overline c\,l^2x)$ is an affine function of $x$. It is positive at the corners, so it is positive on the whole facet. Hence $x\mapsto\overline x/(\abs x^2-\abs y^2)$ is a projective map followed by a reflection, and it takes the facet to a strictly convex polygon. For a black facet, $y=m^2\overline x+c$, and the same is true.

\emph{Angles.} Go counterclockwise around a corner $S$. While we cross a white facet, $l$ stays, and the line $\R m$ turns counterclockwise by the angle of the facet. While we cross a black one, $m$ stays, and the line $\R l$ turns clockwise by its angle. So the conditions for the angles say: at an inner corner each of these two lines makes exactly half a turn, and at an outer corner less than that. By \eqref{pq}, $p=\overline{x_S}m-y_S\overline m$ and $q=x_Sl-y_S\overline l$. These are real linear maps with the determinant $D_S>0$. So they keep the orientation, and they map the lines one to one. Hence the lines $\R p$ and $\R q$ satisfy the same conditions, and all new facets run counterclockwise on the open sheet. So the new tiling is a sheet.

\emph{Totals.} By \eqref{newlength}, the logarithm of a length changes by $\log\abs p+\log\abs q-\log D_S-\log D_T$. We add this up as in \eqref{strand}. Around each white facet the factors $\nu_b-\nu_a$ add up to $0$, so the terms $\log\abs q$ cancel. A crease is the same step from $a$ to $b$ for its black facet. So the terms $\log\abs p$ of a black facet without outer sides cancel, too. A white facet $S-a$, in which $S$ lies between $S-a+x$ and $S-a+y$, contributes $\nu_y-\nu_x$ to the factor of $\log D_S$, up to the sign. Between this facet and the next white one, counterclockwise around $S$, there is the black facet $S+x$. So the next one contributes $\nu_x-\nu_z$ with some label $z$, and the terms of an inner corner cancel. What is left are the numbers $D_S$ of outer corners and the numbers $\abs p$ at outer sides. By \eqref{pq}, they depend only on the outline. So the totals of the inverted sheet and of the old one differ by a number that depends only on the $\nu_i$, the crease pattern and the outline.

The sheets close to the old one with the same outline satisfy $\abs{x_S}>\abs{y_S}$, too. Inversion takes them to the sheets close to the inverted one with its outline, one to one, because inverting twice gives the old sheet. So stationary points correspond to each other.\qed

\section*{A note on process}\addcontentsline{toc}{section}{A note on process}
{\small
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The numerical checks that come with this paper illustrate the statements and enter no proof.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\medskip\noindent{\small Version 2: Section~\ref{othersec} and Appendix~\ref{sums} are new.\par}

\end{document}